\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\usepackage{graphicx}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\allowdisplaybreaks
\title{Lower bounds for three-dimensional random Euclidean spanning and Steiner trees}
\author{Zhehui Bi\\{\small Central South University}\quad{\small\href{https://orcid.org/0009-0004-4953-1512}{ORCID 0009-0004-4953-1512}}}
\hypersetup{pdftitle={Lower bounds for three-dimensional random Euclidean spanning and Steiner trees},pdfauthor={Zhehui Bi},pdfsubject={Geometric probability and computer-assisted bounds}}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For independent uniform points in the unit cube we obtain
computer-assisted lower bounds of \(0.643111\) for the Euclidean
minimum spanning tree constant and \(0.435732\) for the Steiner tree
constant. For short edges we
activate competing three-edge paths independently, then vary the
intensity of intermediate vertices for four-edge paths. For larger thresholds we count components
of up to twelve points, using the Laplacian of the complement graph
and a radial recursion on labelled trees. An open-wedge correction to
a local spectral estimate has the best possible coefficient for that
estimate. Separate concavity of a three-ball union improves the
three-point integral. For Steiner trees a quantitative deletion inequality and the
placement of isolated pairs yield a strictly positive gain over direct
transfer of the dimension-free ratio. For general sampling densities
we give an almost-sure lower bound for the excess and an explicit
limit for its pair contribution under bounded support. The numerical bounds were computed in two
implementations. Generative AI contributed substantially to the
arguments, software and writing. The results await independent human verification.
\end{abstract}


\section{Statement and background}
For \(n\) independent uniform points in the unit cube write \(M_n\) for
the minimum spanning tree length and \(S_n\) for the minimum length of
a network joining the points, allowing additional vertices. Denote the
limiting constants on division by \(n^{2/3}\) by \(\beta_3,\gamma_3\).
For these classical limits see \cite{Steele88,Steele81,Yukich}.
Appendix~\ref{sec:limit} gives a direct proof for our model.

\begin{theorem}\label{thm:main}
With \(c=\sqrt3/(4-\sqrt2)\),
\[
 \beta_3>0.643111,\qquad
 \gamma_3>c\beta_3+0.00495425>0.435732 .
\]
\end{theorem}

Avram and Bertsimas \cite{AB} use a component expansion.
Gupta \cite{Gupta} adapts a planar short-edge exclusion method of
Eriksson \cite{ErikssonMST} to dimension three, reporting \(0.6418\).
The planar sampling density in Dong and Cao
\cite[Sec.~3.4, Eqs.~(26)--(27)]{DC} already incorporates spanning-tree
multiplicity in a related problem on Euclidean tours.
For the three-dimensional MST, Ye \cite{Ye} uses a spanning-tree decomposition for sizes four through
ten, obtaining \(0.6420187636\) and \(0.4300467748\) in a preprint.
A contemporaneous preprint by Eriksson \cite[Theorem 1]{Eriksson3}
reports \(\beta_3\ge0.642617088680\). Its three-edge differentiation
already contains the integral for our earlier three-edge estimate. Its
four-edge argument also uses priority marks and avoids counting the
three-edge event twice. Here we first differentiate in a pair activation
probability, obtaining a stronger three-edge estimate. We then
differentiate the log avoidance probability with respect to the
intensity of the intermediate process. For large
thresholds \cite{Eriksson3} uses total progeny in a branching
process. Here we estimate finite components directly and retain
their spanning-tree multiplicities.

We retain the idea of a split in the distance threshold. We replace
both the local search and the component estimates. No numerical endpoint
from any of these computations enters Theorem~\ref{thm:main}.
The ratio argument is based on Bardamov \cite{Bardamov} and the
independent work of Eriksson \cite{ErikssonST}.

\paragraph{How to check the result.}
Section~\ref{sec:shortproof} gives a short argument for
\(\beta_3>0.642074\), with an elementary four-point contribution,
and the following subsection gives a reduced computer-assisted proof of \(\beta_3>0.643005\).
Only the second of these also improves on the reported value in
\cite{Eriksson3}. The full calculation is in Table~\ref{tab:results}.
The Steiner argument in Section~\ref{sec:steiner}
can be checked separately, using the MST bound only at the last step.

\paragraph{Scaling and localization.}
Dilate the cube to volume \(n\) and divide lengths by \(n\).
This gives exactly the original normalization. In the dilated cube
let \(K(r)\) count components of the graph on edges of length at most
\(r\). The distances are distinct almost surely. Kruskal's algorithm
gives the length as \(\int_0^\infty(K(r)-1)\,dr\), since at radius
\(r\) it has accepted \(n-K(r)\) edges. We restrict the integral to
\([0,T]\) with \(T=5/2\), losing only nonnegative terms. Subtracting
one costs \(T/n\) after normalization.

Set \(v=4\pi/3,\ s=vr^3\). For a unit-intensity Poisson process on
\(\mathbb R^3\), let \(C_k(r)\) count, in expectation per unit volume,
components of exactly \(k\) points. Put \(x_1=0\), join points \(x_i\)
at distance at most one, and let \(V=|\bigcup_i B_1(x_i)|/v\).
The factorial moment formula gives
\begin{equation}\label{eq:poisson}
 C_k(r)=\frac{r^{3(k-1)}}{k!}\int_{(\mathbb R^3)^{k-1}}
 {\bf1}_{\rm connected}\, e^{-s V}\,dx_2\cdots dx_k.
\end{equation}
The factor is \(1/k!\) since we order the other vertices and allow each
vertex to serve as the root. The exponential is the void probability
for further points. All locations and the empty region lie within
\(kr\) of the first point before division by \(r\).

For clarity the same limit holds for the expected count divided by
\(n\) in the binomial model. Integrate the first point uniformly in
the dilated cube. The coefficient acquires the factor
\(n(n-1)\cdots(n-k+1)/n^k\). In the interior the probability of no
additional point is \((1-sV/n)^{n-k}\). At bounded \(r\) the discarded
boundary layer has relative volume \(O(n^{-1/3})\) for each fixed \(k\).
The connected integration domain after scaling is bounded and the
probabilities are at most one. Thus dominated convergence applies,
including in \(r\). Similarly, conditional on two interior endpoints,
the other points in any fixed bounded test region converge in total
variation to unit-intensity Poisson points. Indeed their count is
binomial with the Poisson limit and their conditional positions are
uniform. This suffices for every short-path event used below. Boundary
pairs at bounded separation have expected count \(O(n^{2/3})\).

For an interior pair at separation \(a\), let \(P_{\rm keep}(a)\)
bound from above the probability of passing our local tests for MST
membership in the Poisson limit. Pairs failing a test have a path
of strictly shorter edges and are excluded by the cycle property.
The unordered-pair density per unit volume is \(2\pi a^2\,da\),
from spherical coordinates and a factor \(1/2\). Integrating the
identity \(K(r)=n-\#\{\text{accepted edges of length}\le r\}\)
up to \(R\), then using only sizes 1 to 12 above \(R\), proves
\begin{equation}\label{eq:master}
 \beta_3\ge R-2\pi\int_0^R (R-a)a^2P_{\rm keep}(a)\,da
       +\sum_{k=1}^{12}\int_R^T C_k(r)\,dr .
\end{equation}
We take \(R=867/1000\). The two ranges overlap only on a null set.
We also evaluate the proposed improvement on Ye's original interval
starting at \(7/8\) separately. No infinite-component assumption or
torus comparison is needed.

\section{Counting components by a random labelled tree}
\label{sec:tree}

Fix \(k\ge2\). Choose a uniform labelled tree \(T\) on \(\{1,\ldots,k\}\),
root it at vertex \(1\), and put the root at the origin. On every oriented
edge take an independent displacement uniform in the unit ball. Let \(G\)
join all pairs of resulting positions at distance at most one, including
the tree edges. Write \(m=|E(G)|\), let \(\tau\) count its spanning trees,
and let \(V\) be the volume of the union of its unit balls divided by \(v\).
Then
\begin{equation}\label{eq:treeidentity}
 C_k(r)=\frac{s^{k-1}k^{k-2}}{k!}\,
 \mathbb E\!\left[\frac{e^{-sV}}{\tau}\right].
\end{equation}
Indeed, in the connected-configuration integral, sum over all spanning
trees with weight \(1/\tau\) each. For a fixed tree, changing the nonroot
coordinates to edge displacements is triangular with determinant one in
parent-before-child order. Each displacement integral contributes a factor
\(v\) on passing to the uniform distribution, and Cayley's formula gives
\(k^{k-2}\) choices of the tree.

Define \(\mathcal L_k=\mathbb E\log(k^{k-2}/\tau)\). Applying Jensen's
inequality to the single exponent \(\log(k^{k-2}/\tau)-sV\) gives
\begin{equation}\label{eq:treejensen}
 C_k(r)\ge \frac{s^{k-1}}{k!}
 \exp\!\left(\mathcal L_k-s\mathbb E V\right).
\end{equation}
This step allows arbitrary dependence between the volume and the tree
count.

\subsection{An explicit bound from two and three steps}

Let \(g(t)\) be the overlap of two unit balls at separation \(t\), divided
by \(v\). Adding two spherical caps of height \(1-t/2\) gives
\[
 g(t)=1-\frac{3t}{4}+\frac{t^3}{16}\quad(0\le t\le2),
 \qquad g(t)=0\quad(t>2).
\]
Let \(p_\ell\) be the probability that the sum of \(\ell\) independent
unit-ball steps lies in the unit ball. The sum of two steps has density
\(g(|x|)/v\), and the chance to enter the ball in one further step from
\(x\) is \(g(|x|)\). Hence
\[
 p_2=\int_0^1 3t^2g(t)\,dt=\frac{15}{32},\qquad
 p_3=\int_0^2 3t^2g(t)^2\,dt=\frac{34}{105}.
\]
The sequence \(p_\ell\) is nonincreasing. In fact, averaging a nonnegative
radial nonincreasing function over a translated unit ball preserves radial
monotonicity. By integration over level sets this follows from monotonicity
of the intersection volume of two balls in their separation, which is
immediate by slicing parallel to the line of centres. Apply this repeatedly
to the unit-ball indicator. Each new value at the origin is an average of
values bounded above by the preceding value there.

For two fixed distinct labels their tree distance obeys
\begin{equation}\label{eq:treepath}
 \Pr\{d_T(i,j)=\ell\}=
 \frac{(k-2)!}{(k-1-\ell)!}\frac{\ell+1}{k^\ell},
 \qquad 1\le\ell\le k-1.
\end{equation}
The factorial ratio orders the intermediate labels. For any specified path,
contract its edges and count completions. A fixed forest with component
sizes \(n_1,\ldots,n_a\) has \(k^{a-2}\prod_i n_i\) completions, since a
tree of the contracted components has \(\prod_i n_i^{\deg(i)}\) lifts
and the sum follows from the Pr\"ufer code. This formula also gives one
completion for \(a=1\). The path has one component of size \(\ell+1\)
and the others are singletons, proving \eqref{eq:treepath}.

Conditional on \(T\), the signs of steps along a path do not change their
joint law. Each pair at distance \(\ell\) therefore contributes \(p_\ell\)
in expectation to \(m\). There are \(k-1\) tree edges and on average
\(3(k-1)(k-2)/(2k)\) pairs at distance two. Bounding every longer path
by \(p_3\) gives
\[
 \mathbb E\frac{2m}{k-1}\le D,\qquad
 D=2+(k-2)\left(p_3+\frac{3}{k}(p_2-p_3)\right).
\]
The matrix-tree theorem and AM--GM for the \(k-1\) positive Laplacian
eigenvalues give \(\tau\le k^{-1}(2m/(k-1))^{k-1}\). Concavity of the
logarithm now yields \(\mathcal L_k\ge(k-1)\log(k/D)\).

To bound the volume, expose the vertices in a connected order determined
by \(T\) alone. The first two balls have expected normalized union volume
\(2-p_2=49/32\). For each later vertex keep only its parent and one earlier
tree neighbour of the parent when estimating the volume added.
Choose the eligible neighbour of least label before sampling positions.
Relative
to the parent, the new vertex and the chosen neighbour are independent
uniform steps, even when one of the tree edges is traversed backwards.
A location at distance \(t>1\) from the parent is covered by the new ball
and missed by the chosen neighbour with probability \(g(t)(1-g(t))\).
Locations at distance at most one are already covered. Thus
\[
 \delta=\int_1^2 3t^2g(t)(1-g(t))\,dt
 =\frac{11923}{26880}=\frac{53083}{26880}-\frac{49}{32},
 \qquad \mathbb E V\le U=2-p_2+(k-2)\delta .
\]
For \(k=3\) this volume bound is exact. Substitution in
\eqref{eq:treejensen} gives the explicit estimate
\begin{equation}\label{eq:treebasic}
 C_k(r)\ge\frac{s^{k-1}}{k!}\left(\frac{k}{D}\right)^{k-1}e^{-sU}.
\end{equation}

\subsection{A recursion for the volume and the complement degrees}
\label{sec:treerec}

We can retain all previously covered regions by computing the probability
that a fixed location is missed. For a target at distance \(t\) from the
root let \(X_t\) count vertices farther than one from the target, including
the root if appropriate. Put \(H=\overline G\) and
\[
 M_j=\mathbb E\binom{d_H(1)}{j},\qquad
 f_k(t,y)=k^{k-1}\mathbb E(1+y)^{X_t},\qquad
 F(t,z,y)=\sum_{k\ge1}f_k(t,y)\frac{z^k}{k!}.
\]
The factor \(k^{k-1}\) counts labelled rooted trees with a free choice of
root. Relabelling shows that their root statistics agree with those for
the prescribed label \(1\). Define the radial averaging operator
\[
 (Kf)(t)=\frac1v\int_{|x|\le1} f(|te_1+x|)\,dx,\qquad
 I(t)={\bf1}_{\{t>1\}}.
\]
A rooted tree consists of a root and an unordered set of rooted subtrees.
Each child takes an independent step, so a subtree contributes \(KF\).
Dividing by the factorial of the number of children in the labelled
product gives the formal identity
\[
 F=z(1+yI)\exp(KF).
\]
At \(t=0\) the count \(X_0\) is precisely the complement degree of the
root. The coefficient of \(y^k\) in \((1+y)^{X_t}\) indicates a miss by
every ball. No point beyond distance \(k\) can be covered. Integration
over the target, in units of \(v\), consequently gives
\begin{equation}\label{eq:treemoments}
 M_j=\frac{[y^j]f_k(0,y)}{k^{k-1}},\qquad
 \mathbb E V=k^3-\int_0^k 3t^2
 \frac{[y^k]f_k(t,y)}{k^{k-1}}\,dt .
\end{equation}

Two algorithms evaluate these quantities. In \texttt{tree\_grid.py}
differentiate the formal identity with respect to \(z\) and use
\(zF_z=F+F K(zF_z)\). Thus \(f_1=1+yI\) and
\[
 (k-1)f_k=\sum_{m=1}^{k-1}m\binom{k}{m}f_{k-m}\,Kf_m.
\]
In \texttt{tree\_check.cpp} put \(T_*=F(t,z/2,y)\) and collect forests by
the number \(a\) of children, with
\(W_{n,a}=[z^n](KT_*)^a/a!\). Start at \(W_{0,0}=1\), with impossible
indices zero, and use
\begin{align*}
 [z^k]T_* &= \tfrac12(1+yI)\sum_{a=0}^{k-1}W_{k-1,a},\\
 W_{n,1}&=K[z^n]T_*,\qquad
 W_{n,a}=\frac1a\sum_{m=1}^{n-a+1} W_{m,1}W_{n-m,a-1}\quad(a\ge2).
\end{align*}
In \eqref{eq:treemoments} this replaces \(f_k/k^{k-1}\) by
\([z^k]T_*/(k^{k-1}/(2^kk!))\).

\paragraph{One-sided discretization.}
Every coefficient in \(y\) is nonnegative and nondecreasing in \(t\).
This follows by induction since \(K\) preserves radial nondecrease
(subtract from a constant and apply the preceding level-set argument).
Use right limits on the grid \(i/N\), in particular \(I(1+)=1\).
The single jump has no effect on any integral or the root values at zero.
Beyond \(t=k\) the right limit of \(f_k\) is \(k^{k-1}(1+y)^k\).
On each grid interval use its left endpoint, integrating the kernel
weight of the interval exactly. The resulting coefficients are lower
bounds by induction through either positive recursion. The same rule
in \eqref{eq:treemoments}, with cell weights
\(((i+1)^3-i^3)/N^3\), bounds each \(M_j\) below and \(\mathbb E V\) above.

For the first algorithm, at \(t>0\) the kernel in the radius \(u\) has
density \(3u^2\) for \(0<u<(1-t)_+\) and
\(3u(1-(u-t)^2)/(4t)\) for \(|1-t|<u<1+t\), by the solid angle of the
accessible spherical cap. It vanishes elsewhere. At zero the density is
\(3u^2\) on \((0,1)\). For \(t=i/N>0\) a primitive on the partial shell,
evaluated at \(u=j/N\), is
\[
 \frac{6(N^2-i^2)j^2+8ij^3-3j^4}{16iN^3}.
\]
The implementation uses integer prefix sums, completing all signed
subtractions before rounding down. The second algorithm takes differences
of the normalized intersection volume of balls of radii \(1,u\) at
separation \(t\). For \(|1-u|<t<1+u\) the two cap volumes sum to
\[
 \frac{(1+u-t)^2\big(t^2+2t(1+u)-3(1-u)^2\big)}{16t}
\]
after division by \(v\). For nested balls the value is \(\min(1,u^3)\)
and for disjoint balls it is zero.

\paragraph{Integer arithmetic.}
The first algorithm uses arbitrary precision integers with scale \(10^{15}\).
The second uses scale \(Q=12!\,2^{21}\) internally and \(10^{14}\) for
output. All intermediate divisions round down. For the volume the final
subtraction reverses the direction. For \(k\le12\) and \(N\le1024\),
\(Q k^{k-1}/(2^kk!)\) is an integer at most \(Q/2\), as is checked
directly for the twelve sizes. Thus a stored coefficient, including
forests of size at most eleven, is bounded by \(924Q<2^{64}\). Indeed
the total forest mass at \(y=0\) is twice the next tree mass, and
\(\binom{12}{6}=924\) bounds the binomial factors. A convolution sums at
most \(12\cdot13\) products, with
\(156(924Q)^2<2^{128}\). The kernel has integer total weight at most
\(192N^4\) and its partial-shell numerator is bounded in absolute value
by \(4(144+336+432)N^4<2^{63}\). The missed volume accumulator is bounded
by \((12N)^3Q/2\). Taking the quotient before multiplying the remainder
by the output scale bounds the latter product by
\(10^{14}N^3 Q/2<2^{128}\).

\section{Spanning tree counts and open wedges}
\label{sec:spectrum}

Write \(H=\overline G\), \(L=L_H\), and let \(d_x\) denote the degree
of \(x\) in \(H\). Define
\[
 F_k(G)=\log\frac{k^{k-2}}{\tau(G)},\qquad
 \varphi_k(t)=-\log(1-t/k),\qquad
 g_k(d)=\frac{d}{d+1}\varphi_k(d+1).
\]
The tree representation and Jensen's inequality give
\begin{equation}\label{eq:tree-log-gain}
 C_k(r)=\frac{s^{k-1}}{k!}\,
 \mathbb E\exp\{F_k(G)-sV\}
 \ \ge\ \frac{s^{k-1}}{k!}\,
 \exp\{\mathbb E F_k(G)-s\mathbb E V\}.
\end{equation}
The two random variables in the exponent may be dependent.

\subsection{A sharp correction to the degree bound}

An oriented open wedge in \(H\) is a triple \((x,u,z)\) of distinct
vertices with \(xu,uz\in E(H)\) and \(xz\in E(G)\).
Let \(w_x\) count such triples starting at \(x\), and put
\(W=\sum_x w_x\). Thus each unoriented wedge contributes twice.

Petingi and Rodriguez \cite[Theorem 8 and Corollary 9]{PR} obtain
the degree term below plus \(W/(3k^3)\), by retaining the third
moment's excess over the degree estimate. Romero and Petingi
\cite[Lemma 14]{RP}, \cite[Lemma 27]{RP26} retain an arbitrary
finite list of such exact excesses. We use only the degrees and
\(W\) to account for all orders. This need not dominate a bound
using additional exact spectral moments. The coefficient below starts with
\(1/(3k^3)+3/(2k^4)\) and all later terms are positive.

\begin{proposition}
For every connected simple graph \(G\) on \(k\ge4\) vertices,
\begin{equation}\label{eq:wedge}
 F_k(G)\ \ge\ \sum_x g_k(d_x)+c_k W,\qquad
 c_k=\frac12\left(\varphi_k(1)+\frac{\varphi_k(3)}3-\varphi_k(2)\right)>0 .
\end{equation}
With \(g_k\) fixed, \(c_k\) is the largest possible coefficient.
\end{proposition}

\begin{proof}
On the orthogonal complement of the constants, \(L+L_G=kI\).
Since \(G\) is connected, the spectrum of \(L\) lies in \([0,k)\).
By the matrix tree theorem,
\[
 F_k(G)=\operatorname{tr} \varphi_k(L)
       =\sum_{j\ge1}\frac{\operatorname{tr}L^j}{jk^j}.
\]
The series converges absolutely, with all terms nonnegative.

Fix \(x\) and write \(d=d_x\). The spectral measure of \(L\) at \(e_x\)
is a probability measure \(\mu\) with moments \(m_j=(L^j)_{xx}\).
Direct multiplication gives
\[
 m_1=d,\qquad m_2=d(d+1),\qquad m_3=d(d+1)^2+w_x.
\]
Indeed, if \(T_x\) counts triangles of \(H\) through \(x\), then
\(m_3=d^3+2d^2+\sum_{u\sim_H x}d_u-2T_x\), while
\(w_x=\sum_{u\sim_H x}(d_u-1)-2T_x\).
The case \(d=0\) contributes zero. Otherwise \(t\,d\mu(t)/d\)
has mean \(a=d+1\) and variance \(w_x/d\).

First take \(d\ge2\). For \(t\ge0\) and \(j\ge3\),
\[
 t^{j-1}\ge a^{j-1}+(j-1)a^{j-2}(t-a)
                  +(j-2)a^{j-3}(t-a)^2.
\]
After subtracting the tangent and dividing by \((t-a)^2\), the
quotient is \(\sum_{i=0}^{j-3}(j-2-i)a^{j-3-i}t^i\).
Integrating against the weighted measure yields
\[
 m_j\ge da^{j-1}+(j-2)a^{j-3}w_x
     \ge da^{j-1}+\frac{1+3^{j-1}-2^j}{2}\,w_x.
\]
For the last inequality use \(a\ge3\). For \(j=3,4,5,6\) the
coefficients on the left are at least \(1,6,27,108\), respectively,
and those on the right are \(1,6,25,90\). For \(j\ge7\) use
\(j-2>9/2\). The last bound on \(m_j\) is exact for \(j=1,2\).
Summation with weights \(1/(jk^j)\) gives
\([\varphi_k(L)]_{xx}\ge g_k(d)+c_k w_x\) and shows \(c_k>0\).

Now let \(d=1\), \(w=w_x\), and let \(u\) be the sole neighbor of
\(x\) in \(H\). The star \(S\) consisting of the \(w+1\) edges at
\(u\), with all other vertices isolated, satisfies \(L_S\preceq L\).
It follows that \(\varphi_k(L_S)\preceq \varphi_k(L)\) by inverse order for
positive definite matrices and the identity
\[
 \varphi_k(X)=\int_0^\infty\left(
 ((1+t)I-X/k)^{-1}-(1+t)^{-1}I\right)\,dt .
\]
The star has nonzero eigenvalues \(1\) with multiplicity \(w\)
and \(w+2\) with multiplicity one. The leaf projection weights
give
\[
 [\varphi_k(L_S)]_{xx}=
 \frac{w}{w+1}\varphi_k(1)+\frac{\varphi_k(w+2)}{(w+1)(w+2)} .
\]
For each \(j\ge1\) the corresponding moment is
\[
 \frac{w+(w+2)^{j-1}}{w+1}
   =1+\sum_{i=0}^{j-2}(w+2)^i .
\]
It is convex in \(w\ge0\). For integer \(w\ge0\) the line through its
values at 0 and 1 gives a lower bound. Summing these bounds gives
\(g_k(1)+c_k w\). This proves \eqref{eq:wedge} after summing over \(x\).
Equality holds when \(H\) is a three-vertex path with \(k-3\) isolated
vertices. Its nonzero eigenvalues are \(1,3\) and \(W=2\), proving
optimality.
\end{proof}

\subsection{Averaging over the embedded tree}

For a fixed root \(o\) write \(M_j=\mathbb E\binom{d_o}{j}\).
Since \(G\) contains the tree, \(d_o\le k-2\). With \(\Delta\)
denoting the forward difference, Newton's formula gives
\[
 \mathbb E\sum_x g_k(d_x)
   = k\sum_{j=0}^{k-2} M_j\,\Delta^j g_k(0).
\]
All coefficients are nonnegative. Indeed the series for \(g_k(d)\)
is a positive combination of \(d(d+1)^{i-1}\), \(i\ge1\), whose
monomial coefficients are nonnegative. Each monomial has nonnegative
forward differences at zero. Thus lower bounds on the \(M_j\) suffice.

Root the tree at a prospective wedge center \(u\).
For each child \(z\) at depth at least three, let \(x\) be its parent.
For \(q(t)={\bf1}_{t>1}(1-g(t))\), the probability
that both \(x,z\) lie outside the unit ball about \(u\) is the
mean of \(q\) at the radius of \(x\). The last step to \(z\) is
independent. Since \(q\) is radially increasing, its average over
a unit ball is radially increasing by the same cap comparison used
for the step probabilities. Iterating shows the mean is nondecreasing
in the depth of \(x\): the next average at zero is at least the
current minimum there. At depth two its value is exactly
\(\int_1^2 3t^2g(t)(1-g(t))\,dt=\delta\).
On this event \(xz\) is a
tree edge and we obtain both orientations of an open wedge in \(H\).

The expected numbers at depths one and two are \(2(k-1)/k\) and
\(3(k-1)(k-2)/k^2\). Indeed a fixed path of length \(i\) occurs
with probability \((i+1)/k^i\) by the labelled tree extension formula.
Subtracting the two expectations from \(k-1\), then multiplying by
the \(k\) choices of center and the two orientations, gives
\begin{equation}\label{eq:wedge-mean}
 \mathbb E W\ge
 \frac{2(k-1)(k-2)(k-3)}{k}\,\delta.
\end{equation}
We use \eqref{eq:wedge} and \eqref{eq:wedge-mean} for \(k\ge5\).

\subsection{A four-point calculation}

For \(k=4\) we evaluate the expectation of \(\log\tau(G)\) up to a
single integral. For a connected constraint graph on four vertices,
fix one vertex at the origin, require all specified edges to have
length at most one, and divide the resulting volume by \(v^3\).
Other pairs are unrestricted. This integral is the probability that
the constraints hold under the tree construction for any spanning
tree of the constraint graph, by the unit Jacobian of tree increments.
For a four-cycle the integral is \(p_3\). For the complete graph
write \(P_4\). For the complete graph minus one edge it is
\[
 Q=\int_0^1 3t^2g(t)^2\,dt=\frac{6347}{26880},
\]
by conditioning on the edge shared by the two triangles.

For the relation to the unit-distance pair integral, take
\(|u-z|=1\), \(A=B_1(u)\setminus B_1(z)\),
\(B=B_1(z)\setminus B_1(u)\), where \(B_1(x)\) denotes a unit ball.
Set \(b(w)=|B_1(w)\cap B|\) and \(J=\int_A b(w)\,dw\).
Then
\begin{equation}\label{eq:clique-J}
 \frac{J}{v^2}=\frac{3p_3}{4}
       -\frac{3Q-g(1)^2}{2}+\frac{P_4}{2}.
\end{equation}
To see this, partition each four-point integral according to the
longest specified edge, unique off a null set. Fix that edge at
unit length and a prescribed orientation, and divide the volume
for the remaining two points by \(v^2\). The sum of these sections
over all specified edges equals three times the original integral,
since rescaling from unit length to \(t\) gives the radial factor
\(\int_0^1 3t^2t^6\,dt=1/3\).
Expand the two exclusions in \(J\) by inclusion and exclusion.
All four edges of the cycle have the same section \(3p_3/4\).
In the graph with five edges the shared edge has section \(g(1)^2\)
and each of the other four has section \((3Q-g(1)^2)/4\).
Both subtractions use one of these four sections. All six sections
of the complete graph equal \(P_4/2\), proving \eqref{eq:clique-J}.
The bound \(J<0.2938\) established separately gives
\[
 P_4<\frac{2(0.2938)}{v^2}-\frac32 p_3+3Q-g(1)^2.
\]

Given the tree, denote the probabilities of the three possible
extra edges by \(q_i\), and the spanning tree counts after adding
only edge \(i\) by \(t_i\). For a star these lists are
\((p_2,p_2,p_2)\) and \((3,3,3)\). For a path they are
\((p_2,p_2,p_3)\) and \((3,3,4)\).
Each specified pair of extra edges occurs with probability \(Q\),
and all three occur with probability \(P_4\). Adding exactly two
edges gives eight spanning trees, and adding three gives sixteen.
Consequently
\[
 \mathbb E(\log\tau(G)\mid T)
 =\sum_{i=1}^3(q_i-2Q+P_4)\log t_i
     +3(Q-P_4)\log 8+P_4\log16.
\]
Stars have probability \(1/4\) and paths \(3/4\).
Writing \(a=(\log27+3\log36)/4\), we obtain
\begin{align*}
 \mathbb E\log\tau(G)
  &=\tfrac94 p_2\log3+\tfrac34 p_3\log4
      +Q(3\log8-2a)\\
  &\quad+P_4(a+\log16-3\log8).
\end{align*}
The coefficient of \(P_4\) is \(\tfrac14\log(3^9/2^{14})>0\).
Substituting its upper bound thus gives a lower bound on
\(\mathbb E F_4(G)=\log16-\mathbb E\log\tau(G)\).

\section{Excluding short edges by differentiation}\label{sec:paths}
Scale distances by the proposed edge length \(a\), so that the endpoints
are \(u=0,z=(1,0,0)\), and the background intensity is \(t=a^3\).
Use \(B_1(p)\) for the unit ball centred at \(p\), and set
\[
 A=B_1(u)\setminus B_1(z),\qquad B=B_1(z)\setminus B_1(u),\qquad
 D=\mathbb R^3\setminus(B_1(u)\cup B_1(z)).
\]
All ball-boundary choices below are immaterial. The lune
\(B_1(u)\cap B_1(z)\) of volume \(\lambda=5\pi/12\) must be empty.
Condition on this event. Use independent Poisson processes of intensity
\(t\) on both wings \(A,B\), and a variable intensity \(q\) on \(D\).
Only the bounded part of \(D\) within two units of both endpoints
can mediate a path, so all differentiations are on finite measures.
Let \(E\) be the event that there is neither a pair
\(w\in A,c\in B\) at distance at most one nor a triple
\(w\in A,h\in D,c\in B\) with both \(wh,hc\) of length at most one.
Here and below witnesses are process points. Set \(P(t,q)=\Pr(E)\).
We can take \(P_{\rm keep}(a)=e^{-\lambda t}P(t,t)\) in
\eqref{eq:master}. Figure~\ref{fig:paths} shows the two types of witnesses.
An edge failing either test lies on a cycle whose
other edges are shorter, almost surely.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\linewidth]{paths-map.pdf}
\caption{Planar sections through the proposed edge $uz$ (dashed).
On the left the two wing points are adjacent. On the right the
intermediate point $h$ lies outside both balls and $wc>1$.
Each solid path rules out the dashed edge. The drawing illustrates
one witness at a time. Other witnesses can coexist.
Diagram scripted with OpenAI Codex.}
\label{fig:paths}
\end{figure}

For any decreasing event of positive probability, minus the derivative
of its log probability with respect to a process intensity equals the
integral of the conditional probability that adding the specified point
destroys the event, given the event. This follows by superposing intensity
\(\epsilon\) and retaining the one-point term, since two or more new
points have probability \(O(\epsilon^2)\). The finite-volume Poisson
series also gives differentiability. We use the Mecke formula and
positive association of decreasing events for independent (possibly
marked) Poisson processes \cite{LP}. For these geometric events the latter
also follows by replacing each process by counts on a fine mesh,
moving points to cell centres and applying the product-measure
inequality. Comparisons are strict almost surely in the limiting
configuration. The product-measure inequality follows by induction
from nonnegative covariance of two monotone functions of one variable
with the same monotonicity.

\subsection{All three-edge paths}
Write \(b(w)=|B_1(w)\cap B|\) for \(w\in A\), with the reflected
definition for \(c\in B\). Define
\[
 J=\int_A b(w)\,dw,\qquad Z=J^{-1}\int_A b(w)^2\,dw .
\]

We use a Poisson version of the local Janson bound. Compare
Riordan and Warnke \cite[Remark 1, (14)]{RW}, who credit the
finite inequality to Janson, {\L}uczak and Ruci\'nski. In our
setting the denominator in that bound corresponds to one plus the
number of other conflicts incident to the inserted pair. We give
a direct proof. The following bound also works for any measurable bipartite
relation on two sets of finite volume, with $b$ the neighbour volume
and $J>0$. If the two degree distributions differ, take $Z$ to be
the mean of the two endpoint means under the uniform measure on the
relation. They coincide here by reflection.

\begin{proposition}\label{prop:pairs}
For all $t\ge0$,
\begin{equation}\label{eq:three}
 -\log P(t,0)\ \ge\ Jt\int_0^t e^{-2yZ}\,dy .
\end{equation}
\end{proposition}
\begin{proof}
Keep the point intensities fixed. Write $N$ for the number of
conflicting pairs and $Q(p)=\mathbb E(1-p)^N$. This is the
probability of avoiding all independently activated conflicts when
each pair is activated with probability $p$. Thus $Q(0)=1$,
$Q(1)=P(t,0)>0$, using $0^0=1$. Differentiate for $0<p<1$,
dominated by the integrable $N$. In $N(1-p)^{N-1}$ distinguish one
pair. By the two-point Mecke formula,
\[
 -Q'(p)=t^2\int_{w\in A,c\in B,\ |w-c|\le1}
  \mathbb E\left[(1-p)^N (1-p)^{D(w,c)}\right]\,dw\,dc ,
\]
where on the right $N$ is the old count and $D(w,c)$ counts old
neighbours of the two insertions on their respective opposite wings.
The selected pair itself accounts for the subtracted one.
Both factors are decreasing functions of the old configuration,
so their expectation is at least the product of their expectations.
The latter is $Q(p)e^{-pt(b(w)+b(c))}$, since the two neighbour
counts are independent Poisson variables. They need not be independent
of $N$. Divide by $Q(p)$ and use Jensen over the relation to obtain
$-(\log Q)'(p)\ge Jt^2e^{-2ptZ}$. Integration and continuity at
the endpoints prove the claim.
\end{proof}

For comparison, the intensity interpolation of
\cite[Lemma 4]{Eriksson3} before its final Jensen step leads, on
integrating over the triangle of intensities and using symmetry,
to the estimate $J(\int_0^t e^{-yZ}\,dy)^2$ used in our earlier
draft. Indeed, for wing intensity $s$, replacing the relative
interpolation parameter by an absolute intensity $y$ gives the
exponent $-yb(w)-sb(c)$ on $0\le y\le s\le t$.
Averaging first over the pairs gives the stated square.
The right-hand side of \eqref{eq:three} dominates this square by
Cauchy--Schwarz, strictly for $t,Z>0$.

\subsection{A fourth edge without double counting}
For \(h\in D\), put \(A_h=A\cap B_1(h)\), \(B_h=B\cap B_1(h)\).
For \(w\in A_h,c\in B_h\) at distance greater than one set
\begin{align*}
 B_*&=b(w)+b(c)+\tfrac12(|A_h|+|B_h|),\\
 L_*&=|D\cap B_1(w)\cap B_1(c)|,\\
 D_*&=D_w+D_c,\qquad
 D_w=\int_{D\cap B_1(w)} |(B_1(p)\cap B)\setminus B_1(w)|\,dp ,
\end{align*}
where \(D_c\) uses \(A\) in place of \(B\). Let \(\mu\) be any submeasure
of Lebesgue measure \(dh\,dw\,dc\) on this domain, of positive mass \(I\).
Bars below denote averages with respect to \(\mu/I\).

\begin{proposition}\label{prop:four}
\[
 -\log P(t,t)+\log P(t,0)
 \ \ge\ I t^2 e^{-t\overline B_*}
       \int_0^t \exp\{-q(\overline L_*+t\overline D_*)\}\,dq .
\]
\end{proposition}
\begin{proof}
Differentiate in \(q\) keeping the wings fixed in law. A new \(h\)
destroys \(E\) precisely when both \(A_h,B_h\) are occupied, given \(E\).
Mark the two wing processes independently by uniform marks on \([0,1]\).
For a fixed \(h\), select the unique minimum-mark point of each of these
two sets if present. The Mecke formula for these two witnesses gives
a factor \(t^2\,dw\,dc\,d\alpha\,d\beta\), where \(\alpha,\beta\) are the
inserted marks. There is at most one selected pair per \(h\).
Fix \(w,c\) with \(|w-c|>1\), since otherwise they would
already give the forbidden pair. With the two witnesses removed,
require the following of the original unconditioned processes.
\begin{enumerate}
\item The old configuration satisfies \(E\).
\item There are no earlier marks in \(A_h,B_h\), respectively.
\item Neither inserted point has an old neighbour on the opposite wing.
\item No old point of \(D\) is adjacent to both insertions.
\item No old point of \(D\) joins an insertion to an old point of
the opposite wing \emph{outside the unit ball of that insertion}.
\end{enumerate}
These conditions suffice for the selected pair to witness a new path
upon insertion of \(h\), while preserving \(E\) before that insertion.
Test 3 already excludes the omitted endpoints in test 5.
In particular the smaller cost in test 5 applies to this restricted
event before forming the product. All five tests are
decreasing events of the remaining marked processes. Their joint
probability is bounded below by the product of their probabilities.
We do not apply association under the law conditioned on \(E\).
The first factor cancels \(P(t,q)\) from the log derivative. The next
three factors give
\[
 \exp\{-t(\alpha |A_h|+\beta |B_h|+b(w)+b(c))-qL_*\}.
\]
For the last test condition on the old points of \(D\). The two wings
must avoid two unions of neighbourhoods. The expected sum of these
union volumes is at most \(qD_*\) by the union bound and the first
moment formula. The conditional avoidance probability is exponential
in minus \(t\) times this sum, so Jensen gives a lower bound
\(e^{-tq D_*}\) after averaging. Using the smaller measure \(\mu\)
in the nonnegative integral, Jensen over the two marks and normalized
triples yields
\[
 -\partial_q\log P(t,q)\ge
 I t^2\exp\{-t\overline B_*-q(\overline L_*+t\overline D_*)\}.
\]
Integration proves the claim.
\end{proof}

Priorities and counting four-edge paths only after three-edge
avoidance also occur in \cite[Prop.~7]{Eriksson3}. Here the separate
log derivative in \(q\) cancels the full old avoidance factor and
makes the shared-witness and one-endpoint costs local.
The conditioning is consequential. In the plane through the two
terminals, consider points \(w_1=(.10,.45), w_2=(.10,.93)\),
\(c=(1,.95)\), \(h=(.50,1.10)\), with third coordinates zero and no
other local points. Gupta's closest point is \(w_1\), which misses
\(c\), and the second search finds the path through \(h\). Yet
\(w_2,c\) give a three-edge path already. All tests persist under
sufficiently small perturbations. Thus adding the old second search
to \eqref{eq:three} without accounting for overlap would be unsafe.

\subsection{Bounding the insertion costs}
For \(w\in A\) put \(d=|w-z|\in[1,2]\). On dropping the
exclusion of \(B_1(u)\), the enlarged \(D_w\) counts close pairs in
the two wings about \(w,z\). More precisely put \(r=|p-z|\) and
\(e=|p-w|\). Then \(1\le r\le 2\), \(e\le1\), and the inner
volume is at most \(vg(r)-T_3(d,r,e)\le vg(r)-T_3(d,r,1)\), by
the monotonicity in Section~\ref{sec:geometry}. Integrating the
angular cap of \(B_1(w)\) gives
\begin{equation}\label{eq:walk}
 D_w\le\int_1^2\frac{\pi r}d(1-(r-d)^2)
                (vg(r)-T_3(d,r,1))\,dr <0.8 .
\end{equation}
Indeed on \(nd\in[i,i+1]\), \(nr\in[j,j+1]\) bound each term by
\[
 \frac{\pi(2j+1)}{2ni}
 \left(1-\frac{(|i-j|-1)_+^2}{n^2}\right)
 \left(vg(j/n)-T_3((i+1)/n,(j+1)/n,1)\right).
\]
Sum over \(n\le j<2n\) and maximize over \(n\le i<2n\).
A uses \(n=64\) and the closed formula below, obtaining \(<0.794883\).
B uses \(n=72\) and subtracts the uncovered section volume from a
lower estimate for the longest-side lens, obtaining \(<0.789897\).
The latter uses 32 midpoint panels per half with the \(20\pi\)
variation bound of Section~\ref{sec:arith}.
This gives \(\overline D_*<1.60\) by symmetry.

Let \(x=\langle w,z\rangle\) be the first coordinate
of \(w\), and \(y=1-\langle c,z\rangle\) the reflected coordinate of \(c\).
Since \(1\le|w-c|\le2\) and \(|w-c|\ge1-x-y\), the chord above
the convex function \(v g\) on \([1,2]\) gives
\[
 L_*\le \lambda(2-|w-c|)\le\lambda(1+x+y).
\]
Thus the last cost can be bounded using only the sum of the two marginal
measures of \(x,y\). Section~\ref{sec:geometry} describes the treatment
of \(b(w),b(c)\) and the construction of \(\mu\).

\section{Geometric certificates}\label{sec:geometry}
All numbers used for inequalities are exact rationals or enclosing
intervals. We give the geometry for both implementations. In
particular, the primary three-ball calculation uses a closed formula
and the second calculation uses sections by parallel planes.

\subsection{Three balls and monotonicity}
For three unit balls let \(U(a,b,c)\) and \(T_3(a,b,c)\) be their
union and common volumes, with centre distances \(a,b,c\). Inclusion
and exclusion gives \(U=3v-v(g(a)+g(b)+g(c))+T_3\).
As the sides increase, \(U\) is nondecreasing and \(T_3\)
nonincreasing. To see this for one moving side, rotate the two other
centres about their common vertex. On every sphere about that vertex
the two caps have fixed sizes and overlap less as their centres
separate. Indeed reflect in the bisector plane of the two positions
of the moving cap. A point newly in the moving cap has its reflection
in the lost part, and if it belongs to the fixed cap, so does its
reflection. Inside the first ball this compares common volumes, and
outside it compares unions. For general componentwise increases,
interpolate linearly in side lengths. The strict triangle inequalities
form an open convex set, so locally one can increase the sides
successively. Compactness and continuity give the result up to the
boundary.

For \(d=|w-z|,\ e=|w-u|\) write
\[
 b(d,e)=vg(d)-T_3(1,d,e)=3v-vg(1)-vg(e)-U(1,d,e).
\]
It decreases in \(d\) and increases in \(e\).
On the domain \(1\le d\le2,\ d-1\le e\le1\) the volume element
is \(2\pi de\,\mathrm d d\,\mathrm d e\), by polar coordinates.
For implementation A, divide both axes into cells of width \(1/1152\).
Use the upper \(d\), lower \(e\) for a lower bound on \(b\), and the
opposite corner for an upper bound. On a diagonal half-cell or if the
lower extremum is collinear, zero suffices below. The upper sum may use
the full rectangle. For a rectangle \([i,i+1]\times[j,j+1]\) in mesh
units the weight is \(\pi(2i+1)(2j+1)/(2N^4)\) at resolution \(N\).
Apply this also to \(b^2\). In bounding \(b\) at \(x\le i/n\) for
the insertion costs, partition \(e\) into \([j/n,(j+1)/n]\).
Use \(e=(j+1)/n\) and
\[
 d=\frac{\left\lfloor\sqrt{\max(n^2,n^2+j^2-2in)}\right\rfloor}{n},
\]
since \(d^2=1+e^2-2x\). Skip impossible cells with \(d>1+e\)
and take the maximum over \(j\).

\paragraph{Closed formula used by A.}
Here the largest side is at most two. Write
\(D=(a+b+c)(a+b-c)(a+c-b)(b+c-a)\).
If \(D\le a^2 b^2 c^2\), the circumradius is at least one or the
centres are collinear. For a nonobtuse triangle the common volume
then vanishes, since the smallest enclosing radius is the circumradius.
For an obtuse or collinear triangle the two extreme balls' lens
is contained in the third ball. Indeed if the longest side is \(a\)
and the distance of the opposite vertex to its line is \(h\),
the condition is \(a^2-b^2-c^2\ge 4h\sqrt{1-a^2/4}\).
It puts the whole middle disk of the lens inside the third ball.
The third centre projects onto the longest segment, so within either
half, displacement along the axis away from the middle cannot increase
the squared distance to that centre relative to the farther endpoint.
This proves containment. Coincident centres follow by continuity.

Otherwise put \(r_a=\sqrt{1-a^2/4}\) and use cyclic indexing:
\[
 \cos\theta_a=\frac{a(b^2+c^2-a^2)}{2r_a\sqrt D},\qquad
 \cos\psi_a=\frac{2(b^2+c^2-a^2)-b^2c^2}{4bc\,r_b r_c},
 \quad W_a=r_a^2(\theta_a-\sin\theta_a\cos\theta_a).
\]
All angles are in \([0,\pi]\). The formula is
\[
 3T_3=6\pi-\sum_{\rm cyc}\big(2\psi_a+2a\theta_a+a W_a\big).
\]
For a derivation, split the intersection according to the farthest
centre. On the bisector of the side \(a\) the two equal balls cut a
disk of radius \(r_a\). On the interface of the two farthest-centre cells, the third centre
must be no farther away than either endpoint. This half-plane cuts a
circular segment with half-angle \(\theta_a\): its cutting line lies at signed
distance \((b^2+c^2-a^2)/(4h)\) from the midpoint, with
\(h=\sqrt D/(2a)\). This segment has area \(W_a\).
On the sphere of the opposite vertex the common patch is bounded by
two small-circle arcs. Its two exterior angles are \(\psi_a\), by
projecting the cap normals onto the tangent plane. A cap at plane
height \(b/2\) has geodesic curvature \(b/(2r_b)\) and its arc length
here is \(2r_b\theta_b\). Gauss--Bonnet therefore gives patch area
\(2\pi-2\psi_a-b\theta_b-c\theta_c\).
Finally apply the divergence theorem in each farthest-centre cell
to the displacement from that centre. The spherical flux is the
patch area, the two fluxes on the interface sum to \(-aW_a\), and
the divergence is three. This proves the formula.

\subsection{Components of up to three points}
The first two intensities are
\[
 C_1=e^{-s},\qquad C_2=\frac{s}{2}\int_0^1
             3x^2 e^{-s(2-g(x))}\,dx .
\]
We use 8192 equal cells in \(x\), with exact weights and the upper
endpoint for the union volume. For three points the Jacobian in
the three side lengths is \(8\pi^2 abc\), by integrating two
orientations and changing the angle cosine to the opposite length.
In \eqref{eq:poisson} connectivity requires the second largest length
to be at most one. Partition into cells with sorted upper endpoints
\(i/n\le j/n\le k/n,\ j\le n,\ k\le i+j\).
A uses \(n=96\) and B uses \(n=64\). Include the \(1,3\) or \(6\)
permutations of the cells. For cells cut by a triangle constraint
use \(U\) at the upper corner, which is feasible.

\begin{proposition}\label{prop:concavity}
The volume of the union of three unit balls is concave and
\(\pi\)-Lipschitz in each one of the three side lengths separately.
\end{proposition}
\begin{proof}
We give the needed special case of the volume variation formula of
Csik\'os \cite{Csikos}, then check the monotonicity of its derivative.
Fix two centres \(Y,Z\) and move \(X\) on its sphere about \(Z\),
using \(a=|X-Y|\) as parameter. First work inside the strict
triangle domain with \(0<a<2\). The derivative of volume is the
flux of \(X'\) through the exposed spherical patch of the moving
ball. Indeed in direction \(\omega\) about the old centre the radial
boundary shifts by \(\Delta X\cdot\omega+O(|\Delta X|^2)\).
The fixed balls have boundary on a null set of sphere directions,
so dominated convergence applies to the signed shell integral.
Apply the divergence theorem to the constant field \(X'\) on the
part of the moving ball nearest to \(X\). The two planar outward
normal components are \(-1,0\), from differentiating the two
distances. Thus \(U_a\) equals the area of the nearest-centre
interface between \(X,Y\).

On the bisector this interface is a disk of radius
\(\sqrt{1-a^2/4}\) restricted to the half-plane with coordinate
toward \(Z\) at most \(a\cot\theta/2\), where \(\theta\) is the
angle opposite \(a\). This follows by comparing squared distances
to \(X\) and \(Z\) at the midpoint and along the projection toward
\(Z\). The radius decreases and the cutoff is nonincreasing.
Indeed for fixed remaining lengths \(b,c\), the latter assertion
reduces by the cosine law to
\(\cos\theta\sin^2\theta\le2(1-\cos\theta)\le a^2/(bc)\).
Hence \(U_a\) is nonincreasing between zero and \(\pi\).
Beyond \(a=2\) it vanishes. Continuity covers the endpoints and
degeneracies.
\end{proof}

If \(k\le i+j-2\), the full cell lies in the triangle domain.
Under the density proportional to \(abc\) its coordinates are
independent, with means
\((i-1/2+1/(6(2i-1)))/n\) and the analogous expressions.
Successive Jensen inequalities bound the \emph{mean} of \(U\)
above by \(U\) at these three means. A evaluates it there.
B evaluates at the midpoints on mesh \(1/(2n)\), adding
\(\pi/(6n(2i-1))\) for each coordinate with its own index.
If \(U^+\) bounds the cell mean above, Jensen once more gives
\(\mathbb E e^{-r^3U}\ge e^{-r^3 U^+}\).

Integrate \(abc\) exactly over the feasible part. In mesh coordinates
and multiplied by 720, the full weight is
\(90(2i-1)(2j-1)(2k-1)\). Subtract each triangle violation, ignoring
ties of measure zero. For example \(c>a+b\) is
\(x+y+z< k-i-j+2\) in the unit cell with
\(na=i-1+x,\, nb=j-1+y,\, nc=k-z\).
For the integral of the product of these three affine factors,
use inclusion and exclusion for the three upper faces and the
simplex moments \(m!p!q!L^{3+m+p+q}/(3+m+p+q)!\) for \(x^my^pz^q\)
on \(x+y+z\le L\). Implementation B instead integrates the surviving
simplex for \(k=i+j\) and subtracts the violating simplices for
\(k=i+j-1\). The total of the integer weights is \(330 n^6\).
If \(w\) is such a weight and \(U^+\) the upper volume for its cell,
its contribution to the radial integral is bounded below by
\[
 \frac{8\pi^2w}{6\cdot720 n^6}\int_R^T r^6 e^{-U^+r^3}\,dr .
\]
In both programs volumes are first rounded up on grid \(1/65536\);
A merges upward to \(1/4096\), B to \(1/2048\).

\subsection{The projected submeasure for four-edge paths}
The procedure below constructs a submeasure, so a discarded cell
merely weakens the bound. Rotate \(h\) into the form \((X,0,\rho)\).
Reflect and exchange the two wings to consider only \(X\le1/2\),
with weight two. The domain is inside \(-1\le X\le1/2,\ 0\le\rho\le2\).
In mesh units of \(1/n\), for a box with axial and radial indices
\(i,j\), require
\(\min(i^2,(i+1)^2)+j^2\ge n^2\).
This also puts the box outside the right ball. The exact reflected
volume is \(2\pi(2j+1)/n^3\).
For each such box use the following cross sections for its two wings.

For \(w=(x,y,z')\), first work with \(y\ge0\). In left wing coordinates
the allowed \(z'\) interval set is
\[
 \big([-a,a]\setminus[-b,b]\big)\cap[\rho-c,\rho+c],\qquad
 \begin{cases}
 a^2=1-x^2-y^2,\\
 b^2=1-(1-x)^2-y^2,\\
 c^2=1-(x-X)^2-y^2.
 \end{cases}
\]
Use zero for negative squared radii, giving zero length if the
outer disk or the disk about \(h\) is absent. For the right wing
replace \(X\) by \(1-X\) and use the reflected axial coordinate.
Partition \(x\in[-1,1/2]\) and \(y\in[0,1]\) at the same mesh.
Minimize \(a,c\), maximize \(b\), and take the largest lower and
smallest upper endpoint of the last interval to bound length below.
Reversing these choices bounds it above. Integrate these constants
over the mesh rectangles. This bounds \(|A_h|,|B_h|\) from above
and supplies lower weights for each wing. Both programs take square
roots bracketed by integers at precision \(10^{-6}\) in mesh units.
All subsequent volume weights are rounded in the appropriate
direction at scale \(10^9\).

Collect the absolute transverse coordinate in \(K=32\) bands.
For bands numbered \(i,j\) from zero, a lower bound on transverse
separation is \((i+j)/K\) for opposite signs and
\((|i-j|-1)_+/K\) for equal signs. Each case represents two sign
choices. Combine it in quadrature with the lower axial separation
\(1-x_{\max}-y_{\max}\), where \(x_{\max},y_{\max}\) now denote
the two \emph{axial} upper endpoints in their respective wing
coordinates. Keep only projected distances at least one. The full
distance is at least as large and equality is null. The product of
the two lower weights and the lower box volume is a lower bound on
the volume of the corresponding triples, since the wing estimates
hold for every \(h\) in that box. Restrict Lebesgue measure on each
of these disjoint sets by a constant factor to realize exactly this
smaller mass. This defines \(\mu\).

A uses \(n=256\) with prefix sums across one wing and a second
pass for the reflected marginal. B uses \(n=224\), splits the positive
and negative \(z'\) intervals, and sweeps ordered lists of compatible
axial cells, updating both marginals together. In both cases sum
the mass and the mass times an upper bound for \(|A_h|+|B_h|\).
Divide by the accumulated mass before rounding it for output.
The sum of both axial marginals has normalized mass two before
upward rounding. To evaluate \(\overline L_*\) from upward weights,
sum \(1+x_{\max}\) against this marginal and subtract one, then
multiply by \(\lambda\). All other tests also integrate nonnegative
upper bounds. The resulting inequalities are
\begin{equation}\label{eq:cost}
 I>0.2393,\quad \overline B_*<0.828,\quad
 \overline L_*<1.183,\quad \overline D_*<1.60 .
\end{equation}
The mass and weighted-cost accumulators use 128-bit integers.
For example the supporting \(h\)'s lie in the intersection of the
two radius-two balls minus the union of the two unit balls, of
volume \(9\pi/2\). Each wing is bounded by the lens volume
\(5\pi/12\); the upper sums lie inside the intersection of two balls
of radii increased by \(3/n\), up to rounding (each enlarged slice
moves the coordinates by at most \(2/n,1/n,(1+10^{-6})/n\)).
For the stated meshes even the loose upper bound \(2.85\) per wing
suffices. Hence the cost accumulator is below
\((9\pi/2)(5\pi/12)^2(5.70)10^{36}<2^{127}\).
The integer square-root seeds in A are checked by squaring.

\section{Second geometry calculation and numerical bounds}
\label{sec:arith}
\subsection{Integer disk and sphere sections}
Implementation B uses integer disk geometry. For squared radii \(a,b\)
and squared separation \(h\), a partial lens has area
\(a\alpha+b\beta-\sqrt{4ah-(a+h-b)^2}/2\), where
\(\alpha=\operatorname{atan2}(\sqrt{4ah-(a+h-b)^2},a+h-b)\)
and \(\beta\) exchanges \(a,b\). This follows by subtracting the two
triangles from the sectors. In nested or disjoint cases use the
smaller disk or zero. To enclose angles use the trapezoid rule
for \((1+t^2)^{-1}\) on \([0,1]\) with step \(1/G\), storing at
scale \(S\). The second derivative has magnitude at most two, so the
error from integration is at most \(S/(6G^2)<1\) unit. Rounding the
samples and the total costs at most two further units. Use integer
square roots to locate the smaller argument divided by the larger
in absolute value. A one-cell angular error is at most \(1/G\).
The pairs \((G,S)\) are \((2^{19},2^{36})\) for the path costs
and \((16384,10^9)\) for the three-point term.

To bound \(J\) independently, equation~\eqref{eq:clique-J} reduces
it to \(P_4\). With the longest edge fixed at length one the other
two points must belong to its lens and be neighbours. Let
\(I(a,b,t)\) be the integral over planar disks of squared radii
\(a,b\) of the indicator that the squared distance is at most \(t\).
By a change to differences it is symmetric in the three arguments.
It is homogeneous of degree two, and \(I_a/\pi\) is the intersection
area of the disks of squared radii \(b,t\) at separation \(\sqrt a\).
Hence Euler's identity evaluates \(I\) by disk lenses. Explicitly,
if \(\sqrt a,\sqrt b,\sqrt t\) form a triangle of area \(\Delta\)
with opposite angles \(\alpha,\beta,\theta\), then
\[
 I/\pi=ab\theta+at\beta+bt\alpha-(a+b+t)\Delta.
\]
Otherwise \(I/\pi=\pi\min(ab,at,bt)\).
Write \(x,y\in[0,1]\) for twice the absolute axial coordinates measured
from the midpoint of the fixed edge. With
\[
 a=1-(1+x)^2/4,\quad b=1-(1+y)^2/4,\quad
 t=1-(x\pm y)^2/4,
\]
\(P_4\) equals \(9/(8\pi)\) times the mean of \(I/\pi\) over the unit
square and both signs. This is twice the fixed-edge volume divided
by \(v^2\), as in \eqref{eq:clique-J}.

Here is a midpoint error bound for that mean on a mesh of width
\(h=1/512\). On a cell, the oscillation of \(\partial_a(I/\pi)\)
is at most \(\pi(\operatorname{span} b+\operatorname{span}t)
+2\operatorname{span}\sqrt a\), by annuli and translation of a unit
or smaller disk. Use cyclic bounds for the other derivatives.
The spans of \(a,b,t\) are at most \(h,h,2h\) and their deviations
from the midpoint values at most half these bounds. The mean spans
of the square roots are at most \(h,h,2h\), respectively, by telescoping
in each coordinate for monotone square roots and the derivative
bound for the minus sign. All bounds apply also on the straight
segment between argument triples. Thus the averaged first-order
remainder is at most \((5\pi+6)h^2\). Mean shifts in \(a,b,t\)
on each cell are \(-h^2/48,-h^2/48,-h^2/24\), so the linear
term costs at most \(\pi h^2/12\). The combined bound is \(22h^2\).
To convert the lower sum into an upper bound B adds
\(44h^2+6/G+40/S\), covering the two-sided error, three angles and
the triangle area. Explicitly, in the direct branch the loss per
angle is at most \(1/G+6/S\), counting the grid displacement and
both table errors. When subtracting the tabulated angle, the
displacement has the favorable sign and the safety allowance adds
\(1/G+3/S\) to a table error of at most \(3/S\).
Rounding the constant \(\pi\) or \(\pi/2\) down loses at most
\(1/S\) more. The three angular coefficients sum to at most three.
Rounding the root upward costs at most \(3/(4S)\). The resulting
\(3/G+87/(4S)\) is within the stated budget.

\paragraph{Section error for \(b\) and \(T_3\).}
Take the longest edge of length \(d\) as axis. At \(r\in[d-1,1]\)
the two endpoint balls cut concentric disks whose smaller squared
radius is \(a=1-\max(r,d-r)^2\). The third centre projects to
\(p\in[0,d]\), so the other squared radius \(b=1-(r-p)^2\) satisfies
\(b\ge a\). Integrate the disk lens for \(T_3\), or the uncovered
part of the smaller disk for the wing volume. For \(b(w)\) take
the endpoint order from \(z\) to \(w\) and the third centre \(u\).
Then \(p=\cos\angle wzu\). For fixed \(p\), the intersection of the
endpoint balls decreases as \(d\ge1\) increases, since the axial
coordinates of points in the first ball are at most one. For fixed
\(d\), increasing \(p\) decreases the uncovered part by the cap
comparison. Thus a mesh of widths \(1/512,1/1024\) in \(d,p\) uses
the lower corners for upper bounds on \(b^2\), with weights
\(2\pi d^2\,\mathrm d d\,\mathrm d p\) integrated exactly over
\(d/2\le p\le1\). For the insertion costs the lower \(d\) and
upper \(e\) specified earlier give a lower
\(p=(1+d^2-e^2)/(2d)\), again rounded down on the angular mesh
of width \(1/(2n)\).

Use equal midpoint panels on each side of \(d/2\), with 128 panels per
side for \(T_3\) and 64 for the uncovered part. On either half, the
derivative of the intersection area is \(\alpha a'+\beta b'\)
by the boundary arcs. In the uncovered case replace this by
\((\pi-\alpha)a'-\beta b'\). The clipped angles each have variation
at most \(2\pi\): the cosine before clipping is affine divided by
a constant times \(\sqrt{1-(r-r_0)^2}\), hence its derivative
changes sign at most once. Each squared-radius derivative has magnitude
at most two and variation at most two on a half, at most one when
\(d\ge1\). Consequently the variation of the derivative is bounded
by \(24\pi\) over the two halves separately, or \(20\pi\) when
\(d\ge1\). Collinear cases are evaluated directly.
For panel width \(\delta\), the midpoint error is bounded by the
variation times \(\delta^2/8\), by integrating the error for the
hinge \((r-x)_+\) against the second derivative measure. The split
point is a panel boundary.
The results, rounded outwards, are
\[
\begin{array}{c|ccc}
& J\text{ lower}&J\text{ upper}& Z\text{ upper}\\\hline
 A&0.2916824&0.2937054&0.295286\\
 B&0.2924275&0.2929909&0.296310
\end{array}
\]
We take \(J_0=0.29168\) below, \(J<0.2938\) in the four-point
calculation, and \(Z_0=0.29631\) above.

\subsection{Radial evaluation}
Combining \eqref{eq:three}, Proposition~\ref{prop:four} and
\eqref{eq:cost}, define \(F(t,c)=\int_0^t e^{-qc}\,dq\) and
\[
 A(t)=J_0 t F(t,2Z_0)+
      0.2393\, t^2 e^{-0.828t} F(t,1.183+1.60t).
\]
Then \(P_{\rm keep}(a)\le e^{-\lambda t-A(t)}\) with \(t=a^3\).
Compute the plain lune contribution by subtracting
\(2\pi\int_0^R(R-a)a^2 e^{-\lambda a^3}\,da\) from \(R\).
For the added integral with factor \(1-e^{-A(t)}\) use 32768
equal cells \([x,y]\) in \(a\). In \(A\) use \(x^3\) for positive
powers and integration limits, and \(y^3\) in both exponential rates
and the decreasing exponential. In the prefactor take
\(2\pi(R-y)x^2e^{-\lambda y^3}\). This gives a lower sum.

Implementation A uses Arb at 112 bits and the identity
\[
 \int_l^h r^p e^{-cr^3}\,dr=
 \frac{\Gamma(\alpha,cl^3)-\Gamma(\alpha,ch^3)}{3c^\alpha},
 \qquad \alpha=(p+1)/3 .
\]
B uses rational arithmetic. With \(x=ch^3\), expanding
\(e^{x(1-(r/h)^3)}\) and integrating gives
\[
 \int_0^h r^p e^{-cr^3}\,dr=
 \frac{h^{p+1}e^{-x}}{p+1}\sum_{j\ge0}
 \prod_{i=1}^j\frac{3x}{p+1+3i}.
\]
Round each positive recurrence in the needed direction. Once the
ratio is at most \(1/2\) the remaining tail is at most the current
term. B truncates the upper radius for sizes two and three at
\(3/2\), dropping a positive tail. It encloses \(e^{-x}\) between
\((1-x/2^{60})^{2^{60}}\) and \((1+x/2^{60})^{-2^{60}}\),
rounding every squaring outwards. For logs, with \(y=(x-1)/(x+1)\),
use \(2\sum_{i=0}^{177}y^{2i+1}/(2i+1)\) and upper remainder
\(2y^{357}/(357(1-y^2))\) for \(1\le x\le16\). The forward
differences handle positive and negative signs separately.
B uses \(P_4\le0.159\). The tree mesh is \(N=768\) for both runs.

\begin{table}[ht]
\centering
\begin{tabular}{lrr}
\toprule
Term & A & B\\
\midrule
Original estimate \eqref{eq:treebasic}, sizes 4--10, \(7/8\)&0.00024754468&0.00024754468\\
Improved, sizes 4--10, \(7/8\)&0.00062162561&0.00062161829\\
\midrule
Short range, \(R=0.867\)&0.63409366407&0.63409366407\\
Size 1 &0.00578273967&0.00578273967\\
Size 2 &0.00173798037&0.00173797956\\
Size 3 &0.00078526368&0.00078441957\\
Sizes 4--12 &0.00071267927&0.00071267096\\
\midrule
MST total &0.64311232707&0.64311147385\\
Steiner excess &0.00495427321&0.00495425902\\
Steiner total &0.43573355539&0.43573296966\\
\bottomrule
\end{tabular}
\caption{Lower endpoints rounded down. Totals use unrounded bounds.
The first two rows are comparisons on the earlier threshold interval
and do not enter any total.}
\label{tab:results}
\end{table}

The archive's \texttt{verify.sh A} and \texttt{verify.sh B} recompute
the respective bounds, including all geometric inputs. The checks use
different quadratures and tree algorithms and share the mathematical
inequalities. Table~\ref{tab:results} and \eqref{eq:master} prove
the MST assertion. The remaining assertion follows below, using
\(c>0.6698352\).

\paragraph{Independent polynomial check of the radial step.}
For a third calculation, given the geometric constants, put
\(G(u)=\int_0^1e^{-uy}\,dy\), so \(F(t,c)=tG(ct)\).
In \(A(t)\) replace each exponential and each \(G\) by its degree-nine
Taylor polynomial at zero. These are lower bounds by the sign of
the remainder. Both are decreasing on the relevant interval:
the derivative of the exponential polynomial is the negative of
the degree-eight upper bound, and one can integrate this observation
for \(G\). Their values at the largest arguments are positive.
Replace \(\pi\) in the lune exponent by a lower bound. Now use
the even degree-twelve upper polynomial for the exponential of
the negative of this combined lower hazard. In the loss integral
each monomial \(t^j\) has weight \(R^{4+3j}/((3+3j)(4+3j))\)
before multiplying by an upper bound for \(2\pi\).
The independent rational calculation in \texttt{short\_taylor.py}
gives a short-range lower estimate above \(0.63409464\).
Table~\ref{tab:results} retains the smaller grid estimates.

\subsection{A short certificate independent of the refinements}
\label{sec:shortproof}
For readers wishing to check an improvement over \cite{Ye} with
minimal computation, we give a separate route to \(\beta_3>0.642074\).
Use \(R=7/8\) and \(T=5/2\). Discard the entire four-edge test.
In \eqref{eq:three} take \(J_0=0.2836,\ Z_0=0.317\).
These follow already from the first moment and squared moment sums
in Section~\ref{sec:geometry} with mesh \(1/128\), which give
\(J>0.283667\) and \(Z<0.316272\). In the short-range loss use
\[
 \exp\{-\lambda a^3-J_0 a^3 F(a^3,2Z_0)\}
\]
at the left endpoint of each of 32768 equal cells. This bounds the
probability from above throughout the cell by monotonicity.
Integrate \((R-a)a^2\) exactly there. Keep \(C_1\) as before,
and use 1024 cells for \(C_2\). For a tree on three points the
single optional edge occurs with probability \(p_2\), in which case
\(\tau=3\), and otherwise \(\tau=1\). Thus \eqref{eq:treejensen} gives
\[
 C_3(r)\ge \frac{s^2}{6}\,3^{1-p_2}
          \exp\{-s\cdot53083/26880\}.
\]
It remains to consider size four alone. The argument below can
be checked by hand. In the four-point calculation at the end of
Section~\ref{sec:spectrum}, first average over the stars and paths.
Since the coefficient of \(P_4\) is now positive, substitute
\(P_4\le Q\). Using \(3^5<2^8\) gives
\[
 \mathbb E\log_2\tau\le
 \tfrac94(p_2-Q)\tfrac85+\tfrac32(p_3-Q)+4Q
 =\tfrac{514343}{268800}<\tfrac{23}{12}.
\]
As \((18/17)^{12}<2\), it follows that
\(16\exp(-\mathbb E\log\tau)>72/17\). With \(U=2-p_2+2\delta\),
\[
 C_4(r)>(3/17)s^3 e^{-sU}\quad (r>0).
\]
Put \(s_0=vR^3\) and \(b=34/5\). Then \(s_0>14/5\) and
\(s_0 U<b\) using \(3.14<\pi<355/113\). Also \(e^b<900\).
For \(u=b/8\), indeed
\[
 e^u\le1+u+u^2/2+u^3/6+\frac{u^4}{24(1-u/5)}
 <117/50,\qquad (117/50)^8<900.
\]
Set \(x=(r/R)^3-1\). Retain \(0\le x\le20\), since the new upper
endpoint exceeds 20. Now \(s^3\,dr=(R/3)s_0^3(1+x)^{7/3}\,dx\).
By Taylor's theorem \((1+x)^{7/3}\ge1+7x/3+14x^2/9\).
Multiplying the latter by \(1-x^2/400\) decreases it and makes
it nonpositive beyond 20. Thus for \((a_0,a_1,a_2)=(1,7/3,14/9)\),
\[
 \int_R^T C_4(r)\,dr>
 \frac{R(14/5)^3}{17\cdot900}
 \sum_{i=0}^2 a_i\left(\frac{i!}{b^{i+1}}-\frac{(i+2)!}{400b^{i+3}}\right)
 >0.000260 .
\]
The five disjoint lower contributions in order give
\[
 0.63436065316+0.00528027393+0.00156494864+
 0.00060852577+0.000260=0.64207440150 .
\]
The Arb implementation \texttt{short\_proof.py} needs only the lens
and probe routines in \texttt{geometry.py}. A separate rational check
in \texttt{short\_check.py} uses the four-point identity \eqref{eq:clique-J} and the section method for \(J\)
and a mesh of widths \(1/192,1/384\) for the second moment, giving
\(J>0.292427\), \(Z<0.300693\). Neither route uses an earlier
numerical certificate, a tree recursion, the open-wedge inequality,
or the three-point component grid.

\subsection{A reduced proof exceeding 0.643}
The intermediate route \texttt{verify.sh compact} uses just A.
It avoids the open-wedge correction, all special four-point
calculations, the three-ball concavity argument and both grids for
\eqref{eq:walk}. Keep the same split and use only sizes through nine.
In the three-point sum always take the upper corner.
For sizes four through nine use just \(\sum_x g_k(d_x)\) with the
same recursion up to size nine. This degree bound follows directly
by Jensen for the spectral measure weighted by \(t\), of mean
\(d_x+1\), applied to \(\varphi_k(t)/t\), convex by its power
series. Only the first two local moments of \(L\) are needed here.

Keep the projected submeasure, but replace the bracket in
\eqref{eq:walk} by \(vg(r)\). The resulting elementary upper bound
is
\[
 \frac{\pi^2}{12}\left(\frac{17}3-\frac{11d}5-\frac{54}{35d}\right)
 \le \frac{\pi^2}{12}\left(\frac{17}3-\frac{11}5-\frac{54}{35}\right)<1.60 ,
\]
since it decreases for \(1\le d\le2\). Use \(3.20\) for the
two-endpoint cost in the radial evaluation. The resulting lower
endpoints, rounded down, are
\[
 0.63405223803+0.00578273967+0.00173798037+
 0.00076864780+0.00066475081>0.643005 .
\]
The reduction is in the number of lemmas. Its projection still uses
the full mesh.

\section{A strict improvement over transferring the Steiner ratio}
\label{sec:steiner}

Write $S(P),M(P)$ for the Euclidean Steiner and minimum spanning tree
lengths on a finite set $P$ of distinct terminals. Put
$c=\sqrt3/(4-\sqrt2)$ and $\rho=2^{-1/2}$.
Bardamov \cite{Bardamov} and Eriksson \cite{ErikssonST} give the
dimension-independent inequality $S(P)\ge cM(P)$ in preprints.
Their finite-size improvements in Theorem 1.1 of \cite{Bardamov}
and Theorem 1 of \cite{ErikssonST} vanish after our normalization.
Indeed the two longest edges in the unit cube are bounded by $\sqrt3$
each and the other ratio correction is $O(1/n)$ times $M(P)$.
The sum over isolated pairs below has a strictly positive limiting
lower bound after taking normalized expectations.
We adapt Bardamov's force construction and deletion argument, with
a quantitative trace estimate and a modified placement at isolated pairs.
We include the underlying argument, so no Steiner ratio conjecture or
computer verification of either preprint is needed.

\begin{theorem}[Simultaneous pair payments]\label{thm:pairs}
For $|P|\ge3$ put $a_{ij}=|p_i-p_j|$ and
$D_{ij}=\min_{q\in P\setminus\{p_i,p_j\}}\min(|q-p_i|,|q-p_j|)$.
Let $\ell=1.04$, $H=12$, $b=0.1084$. Let $W$ interpolate linearly
between these knots, given as $(100z,10^6W(z))$:
\[
\begin{array}{rrrr}
(104,0)&(107,7432)&(108,8672)&(193,100812)\\
(194,101822)&(210,109479)&(220,113647)&(235,119181)\\
(250,124005)&(270,129554)&(300,136422)&(340,143622)\\
(390,150484)&(450,156660)&(600,166624)&(800,174049)\\
(1200,181445)&&&
\end{array}
\]
In every Euclidean dimension we have
\begin{equation}\label{eq:pairbonus}
 S(P)\ \ge\ cM(P)+
 \sum_{\substack{i<j\\D_{ij}\ge\ell a_{ij}}}
 a_{ij}W\big(\min(H,D_{ij}/a_{ij})\big).
\end{equation}
Consequently the three-dimensional random Steiner constant satisfies
\begin{equation}\label{eq:steinerbonus}
 \gamma_3>c\beta_3+0.00495425 .
\end{equation}

\end{theorem}
We prove the deterministic assertion first. The trace argument only
needs $b$. Any increasing continuous piecewise linear function starting
at zero and lying below both payoffs in the placement argument works.

Figure~\ref{fig:pay} illustrates the dependence on the isolation ratio.
\begin{figure}[htbp]
\centering
\includegraphics[width=.91\linewidth]{pair-curve.pdf}
\caption{The gain in \eqref{eq:pairbonus} divided by pair separation $a$
when the nearest third terminal is at distance $D$ from the pair.
The dots are the 17 knots in Theorem~\ref{thm:pairs}. The plot ends
at 14 for display only. The gain stays constant beyond 12.
Plot scripted with OpenAI Codex from the knot table.}
\label{fig:pay}
\end{figure}

\subsection{The force construction}
From any finite connecting network take a tree, prune nonterminal
leaves, suppress nonterminal vertices of degree two, and attach a
zero-length leaf at each internal terminal, moving its label there.
Resolve higher degrees into trivalent vertices with zero-length edges.
These operations do not increase length. In the resulting abstract tree
$T$ cut an edge and send opposite unit vectors down the two sides.
At each fork replace a vector $g$ by
$g/2\pm(\sqrt3/2)t$ with a fresh orthogonal unit axis $t$.
All axes, including the initial one, are mutually orthogonal in an
auxiliary Euclidean space. The leaf vectors $f_i$ sum to zero and the
sum on either side of any edge has norm one. For distinct leaves
\[
 \langle f_i,f_j\rangle=-2^{1-d_T(i,j)}
\]
where the distance counts edges. Indeed, two siblings have inner product
$-1/2$ and subsequent steps halve the product, starting instead at $-1$
for opposite sides of the cut.

Any images $y_i$ satisfying $\|y_i-y_j\|\le a_{ij}$ give a lower
bound $\sum_i\langle f_i,y_i\rangle$ on the realized tree length.
To see this, extend the assignment without expansion to each extra
position $x$ in turn. Maximize
$\Phi(w)=\sum_i w_i(\|y_i\|^2-\|x-p_i\|^2)-\|\bar y\|^2$
over probability weights on already assigned positions, with bars
denoting weighted means. The pairwise variance identity gives
$\Phi(w)\le-\|x-\bar p\|^2$. At a maximizer the derivative toward each
simplex vertex gives $\|y_i-\bar y\|^2-\|x-p_i\|^2\le\Phi(w)$,
so $\bar y$ works. Expanding along root-to-leaf paths now proves the
bound by the unit edge sums and Cauchy--Schwarz.

For any partition into $k$ colors let the rows of $G$ be the sums of
the forces of each color, and write $K=GG^\top$, $B=\sqrt K$,
$R=B^\dagger$ (inverse on the orthogonal complement of the constants,
zero on constants). For $k\ge2$, $K$ is a complete weighted graph
Laplacian with strictly positive weights by the leaf inner products.
The rows of $Z=\rho RG$ are at mutual distance one and have norm at
most $\rho$, since $ZZ^\top=(I-{\bf1}{\bf1}^\top/k)/2$.
They give work $\rho\,\operatorname{tr}B$. For $k=1$ use the zero row.

\paragraph{One leaf per color.}
In this case $\rho\,\operatorname{tr}B\ge c(k-1)$.
Here are details of the elementary estimate in \cite{Bardamov}.
Use coordinates indexed by the $k$ leaves. At each leaf $i$ put
$w_i=\mu_i=e_i$ and $q_i=1$. At a fork $A$ with children $U,V$ set
\[
 \begin{aligned}
 w_A&=\rho(w_U+w_V), & t_A&=\rho(w_U-w_V),\\
 \mu_A&=(\mu_U+\mu_V)/2, & q_A&=\langle w_A,\mu_A\rangle
 =\rho(q_U+q_V)/2 .
 \end{aligned}
\]
For cut sides $A_1,A_2$ start with $\pm\rho(w_{A_1}-w_{A_2})$
and split using the $t_A$, assigning the plus sign to $U$.
These axes are orthonormal by the recursive orthogonal change of
basis. The new force matrix $F$ still has $FF^\top=K$, whence
$\operatorname{tr} F\le\operatorname{tr}B$ by the singular value
decomposition. Compute the work at $\rho e_i$. An incoming vector
contributes through its descendants with weights $\mu_A$, by halving.
Thus the two starting vectors contribute $(q_{A_1}+q_{A_2})/2$, and
each split contributes
$\sqrt3(q_U+q_V)/4=c(q_U+q_V-q_A)$.
Summing gives $\rho\operatorname{tr}F=ck-(c-1/2)(q_{A_1}+q_{A_2})
\ge c(k-1)$ since $0\le q_A\le1$ and $c<1$.

\subsection{A quantitative deletion inequality}
For any complete positive-weight Laplacian $K$ with $k\ge2$ put
$d_x=K_{xx}$ and $\eta=35/72$.
For distinct $x,u,v$ we have
\begin{equation}\label{eq:mixedroot}
 (e_x-e_u)^\top R(e_x-e_v)\ \ge\ \eta/\sqrt{d_x}.
\end{equation}
Indeed set $N=(sI+K)^{-1}$ for $s>0$ and $p_i=N_{ix}/N_{xx}$.
The inverse, and inverses of principal submatrices of $sI+K$,
are entrywise nonnegative by the minimum principle. Thus $p_x=1$
and $0\le p_i<1$ elsewhere by the maximum principle. Write
$A=d_x/s$, $w_{ij}=-K_{ij}$ for $i\ne j$ and $q_i=p_i/(1-p_i)$
for $i\ne x$. The column equations give
\[
 \begin{aligned}
 N_{xx}^{-1}&=s+d_x-\sum_{i\ne x}w_{xi}p_i,\\
 s p_i&=w_{xi}(1-p_i)+
 \sum_{j\ne i,x}w_{ij}(p_j-p_i)\quad(i\ne x).
 \end{aligned}
\]
Multiply the latter equations by $1/(1-p_i)$ and then, separately,
by $q_i$. On summing, the internal edge terms are nonpositive in
both cases since both multipliers increase with $p_i$. This gives
\[
 \sum_{i\ne x}q_i\le A,\qquad
 \sum_{i\ne x}\frac{q_i^2}{1+q_i}\le\sum_{i\ne x}w_{xi}p_i/s.
\]
Block inversion gives $N_{uv}-N_{ux}N_{xv}/N_{xx}\ge0$,
the corresponding entry in the inverse with $x$ removed. Thus
$(e_x-e_u)^\top N(e_x-e_v)\ge N_{xx}(1-p_u)(1-p_v)=1/(sD)$, where,
putting $t=q_u+q_v\le A$, we have
\begin{align*}
 D&=(1+q_u)(1+q_v)\left(1+A-\sum_{i\ne x}w_{xi}p_i/s\right)\\
  &\le(1+A)(1+t)-t^2+(3+A-t)q_u q_v\\
  &\le 1+A+(1+A)t+(A-1)t^2/4-t^3/4\\
  &\le 1+2A+3A^2/4+A^3/27
  \ \le\ (1+A)^2(1+A/25).
\end{align*}
We kept the two terms $i=u,v$, used $q_u q_v\le t^2/4$,
and substituted $t=Ay$ with $0\le y\le1$, so
$y-y^2/4\le3/4$ and $y^2(1-y)/4\le1/27$.
The last comparison holds coefficient by coefficient.

Integrating the mixed product against $s^{-1/2}ds/\pi$ gives the
product with $R$ by the scalar inverse square root formula on the
positive spectrum. With $s=d_x t$ its lower bound is $d_x^{-1/2}$
times the integral of
\[
 \frac{t^2}{(t+1)^2(t+1/25)}
 =\frac{1}{576(t+1/25)}+\frac{575}{576(t+1)}
 -\frac{25}{24(t+1)^2}
\]
against $t^{-1/2}dt/\pi$. The three terms integrate to
$5/576+575/576-25/48=35/72$, proving \eqref{eq:mixedroot}.

For $u=v\ne x$ we need a stronger simultaneous estimate. Write
$a_i=1/\sqrt{d_i}$, $w=e_x-e_u$ and $y=a_xe_x-a_ue_u$.
Since $BR$ projects onto the orthogonal complement of the constants,
\[
 (a_x+a_u)^2\le(w^\top Rw)(y^\top By),\qquad
 y^\top By\le\sum_{i\in\{x,u\}}a_i^2(B_{ii}+|B_{xu}|)
 \le\sqrt2(a_x+a_u).
\]
The last step uses the squared row norms $d_i$ of $B$.
Thus $w^\top Rw\ge \rho(a_x+a_u)$.

Delete a leaf whose color $x$ is repeated, suppress its adjacent fork,
and recompute the forces. Denote the new color matrix by $K'$.
Independently sample a leaf in each remaining branch by fair choices
at forks, and call their colors $u,v$. Set $J_{ij}=(e_i-e_j)(e_i-e_j)^\top$.
The deleted leaf's weights to these branches are half the sampling
probabilities. Cross-branch weights double from half the joint
probabilities, since one edge disappears. Thus
\[
 K-K'=\tfrac12\,\mathbb E[J_{xu}+J_{xv}-J_{uv}].
\]
For $K_\theta=K'+\theta(K-K')$ and $R_\theta=(\sqrt{K_\theta})^\dagger$,
each realization inside the expectation (including the factor $1/2$)
has trace against $R_\theta$ equal to the mixed product above.
If $u=x$ or $v=x$ it vanishes as a matrix. For $u,v$ distinct and
different from $x$ its diagonal is $e_x$. For $u=v\ne x$ the diagonal
is $e_x+e_u$. Along this interpolation all degrees
are nondecreasing. Put $\Delta_i=\sqrt{K_{ii}}-\sqrt{K'_{ii}}$
and $\mathcal T(K)=\rho\operatorname{tr}\sqrt K$.
On the fixed positive subspace, differentiating the square and taking
the trace against its inverse square root gives
$(\operatorname{tr}\sqrt{K_\theta})'
=\operatorname{tr}(R_\theta(K-K'))/2$.
In the distinct case pay coefficient $\eta$ for the derivative of
the square root of the $x$-degree. In the coincident case pay $\rho$
for each of the two derivatives. By linearity and integration,
\begin{equation}\label{eq:debit}
 \mathcal T(K)-\mathcal T(K')\ge
 \rho\eta\Delta_x+\tfrac12\sum_{i\ne x}\Delta_i .
\end{equation}
Every degree is at least one, by repeating the deletion until all
colors are singletons.

\subsection{A trace bound for marked colors}
\begin{proposition}\label{prop:marked}
For a trivalent tree with the leaf forces above, partitioned into
$k\ge2$ nonempty colors, mark any subset $S$ of colors each consisting
of precisely two leaves with no common neighbor. Then
\begin{equation}\label{eq:tracebonus}
 \mathcal T(K)\ge c(k-1)+b|S|.
\end{equation}
\end{proposition}
\begin{proof}
For a marked pair the degree is $2-2^{2-d_T(i,j)}\ge3/2$.
Give each marked color the credit
\[
 P_i=\frac{b}{\sqrt{3/2}-1}
         \min\{\sqrt{K_{ii}}-1,\sqrt{3/2}-1\}.
\]
Initially this equals $b$. Its slope in the square root is less than
$1/2$. Thus \eqref{eq:debit} pays for all decreases of credits of
colors other than $x$. First delete repetitions of unmarked colors.
Whenever a marked pair shares a neighbor, its credit is zero and we
reduce it to a singleton too. Next, while a marked pair has distance
at least four, delete one of its leaves. For this color the decrease
is covered since $\rho\eta(\sqrt{7/4}-1)>b$. Continue to remove
same-color siblings as they arise. No color disappears.

There remain only singletons and marked pairs at distance three.
Two such pairs crossing on a four-leaf tree have $K=3J_{xy}/2$,
so $\mathcal T(K)=\sqrt{3/2}>c+2b$ and we can stop.
Otherwise take a remaining pair of color $x$ on the path $i-a-a'-i'$.
Let $\mu,\nu$ be the color distributions of the fair branching walks
down the other branches at $a,a'$. They have disjoint supports:
a color in both would have distance at least three, and equality
forces both branches to be single leaves, the crossing case.
Deleting $i$ and suppressing $a$ therefore leaves all other pair
distances unchanged. The order matters. For example, a fork with
leaves of colors $y,z$ at one side and a single $y$ at the other
would violate disjointness before the distance-four pair is removed.

Put $m=(\mu+\nu)/2$, $w=(\mu-\nu)/2$, $u=e_x-m$ and
$h=\|m\|^2=\|w\|^2$. Parametrize the interpolation by the degree
$d$ of $x$ increasing from $1$ to $3/2$. The weights from $x$
are $dm$ and those across the two branches are
$(1-d/2)\mu\nu^\top$ by the leaf products. With $K_{\rm in}$
the Laplacian on internal edges of the two color sets, this gives
\[
 K(d)=K_{\rm in}+\sum_{\xi=\mu,\nu}(\operatorname{diag}\xi-\xi\xi^\top)
          +d uu^\top+(4-d)ww^\top.
\]
The first terms are positive semidefinite and independent of $d$.
Testing $K(d)\succeq(4-d)ww^\top$ on $K(d)^\dagger w$ and applying
Cauchy--Schwarz gives $w^\top Rw\le\sqrt{h/(4-d)}$ for
$R=(\sqrt{K(d)})^\dagger$.

Let $j$ count the side branches consisting of a single leaf. Such a
leaf has a singleton color and degree one. In any other branch a color
has mass at most $3/4$: there are at most two leaves of that color,
and at most one can have mass $1/2$ since equal-color siblings have
been removed. The sum of squares is then at most $5/8$, by moving
mass to the largest atom up to the cap. Consequently
\[
 h\le 5/16+3j/32,\qquad
 m^\top K(d)m\le 3h/2-j/8,\qquad
 u^\top K(d)u\le d(1+2h)+3h/2-j/8 .
\]
Indeed the off-diagonals are nonpositive, all other degrees are at
most $3/2$, and each single-leaf side gives $m_i^2=1/4$.
By spectral Jensen at $u\perp{\bf1}$,
$u^\top R u\ge(1+h)^{3/2}/\sqrt{u^\top K(d)u}$.
Since $K'(d)=uu^\top-ww^\top$, integrate the trace derivative,
using Jensen at the mean $d=5/4$ on the positive term. The work
increment is at least $\rho(A-E)$, where
\[
 A=\frac{(1+h)^{3/2}}{4\sqrt{5/4+4h-j/8}},\qquad
 E=\sqrt h(\sqrt3-\sqrt{5/2}).
\]
For $t=h-5/16$, tangent planes at $t=j=0$ give
\[
 A\ge0.23774(1+12t/35+j/40),\qquad
 E\le0.08437(1+8t/5).
\]
Indeed $X^{3/2}/\sqrt Y$ is the perspective of the convex function
$x^{3/2}$, while $\sqrt h$ is concave. The tangent factors are
positive, and the two values at the point of tangency are rounded
outwards. The coefficient of $t$ in the lower bound for $A-E$ is
negative. Substituting $t\le3j/32$ leaves a nonnegative coefficient
of $j$. Thus $A-E\ge0.15337>1.4143b>\sqrt2\,b$.
This pays for the last-stage deletions, one at a time. Summing the
payments and using the one-leaf bound or the crossing case proves
the result.
\end{proof}

\subsection{Placing the isolated pairs}
Select all pairs with $D=D_{ij}\ge\ell a_{ij}$ and write $a=a_{ij}$,
$L=\min(D,Ha)$. The pairs are disjoint since $\ell>1$.
Call a pair a cherry if its leaves share a neighbor in $T$.
At threshold $t$ color by components of the graph on terminals with
edge lengths at most $t$, identifying each selected
cherry from time zero. Before time $a$ this merges two singletons,
and after time $a$ it changes nothing. By Kruskal's formula, integrating
$k(t)-1$ gives $M(P)$ minus the sum of $a$ over selected cherries.
Each selected noncherry is a two-leaf color for $a<t<L$ with
$K_{xx}=2-2^{2-d_T(i,j)}\ge3/2$ and $k\ge2$. Mark all such colors at once.
By \eqref{eq:tracebonus} each contributes an extra
$b(L-a)\ge aW(L/a)$ after integration, using the knot inequalities
$W(z)\le b(z-1)$. All placements use the same original tree and
leaf vectors. Deletions only estimate the trace at each threshold.

For a selected cherry, at each $0\le t<L$ its color contains exactly its
two leaves and $k(t)\ge2$, since every outside terminal is at distance
at least $D$ from both. Multiply its common row of $Z(t)$ on this
interval by $\sqrt{1-a^2/(2L^2)}$. Apply this change simultaneously
to all selected cherries and leave all remaining rows unchanged.
Integrate each leaf's assigned row over $t$. Finally separate the two leaves of each selected
cherry by adding opposite offsets
$\pm(a/2)(f_i-f_j)/\sqrt3$, with plus at $i$.
These unit directions are mutually orthogonal and orthogonal to all
rows at all thresholds since the two leaves have identical inner products
with every outside force and occur together in every color partition.

To verify nonexpansion, the two leaves of a selected cherry are exactly
distance $a$ apart. For any other pair at distance $d$, write $a_i,L_i$
for its first endpoint's selected cherry parameters, if any, and
similarly for $j$, omitting absent terms. Then $L_i,L_j\le d$.
Before offsets the row difference vanishes for $t>d$. On $[0,d]$ its
norm is bounded by
\[
 \sqrt{1-\sum_{r\in\{i,j\}}\frac{a_r^2}{4L_r^2}{\bf1}_{\{t<L_r\}}}.
\]
Indeed the squared distance between distinct scaled rows with factors
$q,q'$ is $(q^2+q'^2-(q-q')^2/k)/2$. To integrate this bound, append
orthogonal scalar coordinates $a_r{\bf1}_{\{t<L_r\}}/(2L_r)$ to the
row difference, one per endpoint. The augmented vector has norm at
most one throughout $[0,d]$, and its integral has exactly the norm of
the final difference including offsets. This proves the required bound.

The two offsets add work $\sqrt3\,a/2$. The common color force has
norm one, so shrinking costs at most $\rho(L-\sqrt{L^2-a^2/2})$.
After the lost $ca$, the net gain divided by $a$ is at least
\[
 g(z)=\sqrt3/2-c-\rho(z-\sqrt{z^2-1/2}),\qquad z=L/a .
\]
The function $g$ is concave for $z\ge\ell$. Both $W(z)\le b(z-1)$
and $W(z)<g(z)$ hold at each displayed knot, by squaring or the
checks below. By linear interpolation both topologies give at least
$aW(L/a)$.
The work bound for every tree proves \eqref{eq:pairbonus}.

\subsection{Averaging the gain}
Use the cube of volume $n$ with $n$ uniform terminals and divide lengths
by $n$. The means converge by Appendix~\ref{sec:limit}.
Write $d\nu=W'(z)\,dz$ on $[\ell,H]$.
For a pair at distance $a$, its contribution to the extra term in
\eqref{eq:pairbonus} equals $a\int{\bf1}_{\{D_{ij}\ge za\}}\,d\nu(z)$.
There is no atom since $W(\ell)=0$. The forbidden volume is at
most $va^3F(z)$, with $v=4\pi/3$ and
$F(z)=z^3+3z^2/4-1/16$ by the two-ball lens formula. The conditional
void probability is at least $(1-va^3F(z)/n)_+^{n-2}$.
For each fixed displacement the fraction of admissible first positions
tends to one. Fatou's lemma, with unordered-pair coefficient
$(n-1)/(2n)$ after integrating the first position, gives
\[
 \begin{aligned}
 \gamma_3-c\beta_3&\ge 2\pi\int\!\int_0^\infty
 a^3 e^{-va^3F(z)}\,da\,d\nu(z)\\
 &=\frac12\left(\int_0^\infty e^{-vr^3}\,dr\right)
 \int F(z)^{-4/3}\,d\nu(z) .
 \end{aligned}
\]
The equality follows by rescaling and integration by parts.

For A use $\Gamma(4/3)/v^{1/3}$ for the radial integral and
8192 midpoint panels per linear segment. This bounds the second
integral below because $7(F')^2-3FF''=
45z^4+45z^3+99z^2/8+9z/8+9/32>0$, so $F^{-4/3}$ is convex.
For B put $y=z+1/4$. Then
\[
 F^{-4/3}=y^{-4}\left(1-\frac{3}{16y^2}-\frac1{32y^3}\right)^{-4/3}.
\]
Integrate just terms $0$ through $5$ of the positive binomial
series on each segment. For the radial integral retain $[0,3/2]$,
use $\pi<355/113$, and integrate the degree-45 Taylor lower polynomial
for the exponential. This gives
\[
 \frac32\sum_{m=0}^{45}\frac{(-3195/226)^m}{m!(3m+1)}
 >0.55396011,\qquad \int F^{-4/3}\,d\nu>0.01788669 .
\]
The unrounded product divided by two exceeds $0.00495425$ in
both calculations. This proves \eqref{eq:steinerbonus}.

\paragraph{Scope of the formal checks.}
The file \texttt{Deletion.lean} checks the algebra bounding $D$,
the two supporting-plane comparisons after squaring, the linear
margin, and finite integer comparisons. For the knots it uses
$\sqrt3/2-c>0.19619018$ and $\sqrt2>1.41421356$, testing
$(z-1.41421356(0.19619018-W))_+^2<z^2-1/2$.
The companion \texttt{Spectrum.lean} checks the all-order coefficient
comparison, the inductive step for the power remainder and the
cosine inequality in Proposition~\ref{prop:concavity}.

The geometric, probabilistic, spectral and integration arguments
are given here as ordinary mathematical proofs.

\subsection{The pair contribution for general sampling densities}
\label{sec:density}
The same deterministic result gives a distributional consequence without
assuming that either tree length has a limit. For general laws of large
numbers for local scores see Penrose \cite{Penrose}. We give the argument
for this score to specify its constant and the scope of the moment
assumptions.

\begin{theorem}\label{thm:density}
Let $d\ge2$ and let the points be independent with a common probability
density $f$ on $\mathbb R^d$. Write $Q_n$ for the pair sum in
\eqref{eq:pairbonus}, $v_d$ for the volume of the unit ball and
\[
 F_d(z)=|B_z(0)\cup B_z(e_1)|/v_d,\qquad
 K_d=\frac{\Gamma(1+1/d)}{2v_d^{1/d}}
             \int_\ell^H F_d(z)^{-1-1/d}\,dW(z)>0 .
\]
Almost surely,
\[
 \liminf_n n^{1/d-1}(S_n-cM_n)
 \ \ge\ \liminf_n n^{1/d-1}Q_n
 \ \ge\ K_d\int_{\mathbb R^d} f^{1-1/d}.
\]
The same bounds hold with expectations of the nonnegative variables,
allowing infinity. If the support is bounded, the normalized pair
sum itself converges to the right-hand side almost surely and in $L^1$.
\end{theorem}
\begin{proof}
Put $t=n^{-1/d}$, $\mu=f\,dx$. Truncate the normalized sum to
$a\le Rt$ for positive integers $R$ and call it $T_{n,R}$.
For $U(h,z)=B_{z|h|}(0)\cup B_{z|h|}(h)$, conditioning on the first
two terminals at $x,x+th$ gives
\[
 \mathbb E T_{n,R}=\frac{n-1}{2n}\int f(x)
 \int_\ell^H\int_{|h|\le R}|h| f(x+th)
 (1-\mu(x+tU(h,z)))^{n-2}\,dh\,dW(z)\,dx .
\]
The inner double integral times $(n-1)/n$ is bounded by $RW(H)$:
given $x$, it is the expected scaled reward of its unique eligible
partner, or zero. At each Lebesgue point of $f$ the quantity
\[
 \int_{|y|\le(H+1)R}|f(x+ty)-f(x)|\,dy
\]
tends to zero. This controls both the $L^1$ change in the translated
density and, uniformly, the error in replacing $n\mu(x+tU)$ by
$f(x)|U|$. Thus in the limit the inner integral uses $f(x)$ and
$e^{-f(x)v_d |h|^d F_d(z)}$. Dominated convergence in $x$, followed
by monotone convergence as $R$ increases and radial integration,
gives $K_d\int f^{1-1/d}$.

At fixed $n,R$ insert a point $q$ into a configuration of $n-1$ points.
At most one new pair can qualify, and an old payment can decrease
only if an endpoint is within $Ha$ of $q$. In the class $A/2<a\le A$,
$A=Rt\,2^{-j}$, $j=0,1,\ldots$, these nearby endpoints for different
pairs lie in $B_{HA}(q)$ and are separated by at least $\ell A/2$.
Packing disjoint open balls of radius $\ell A/4$ shows that there
are at most $C_d=(1+4H/\ell)^d$ of them. Summing the geometric series
and using deletion and insertion with the normalization held fixed,
one replacement changes $T_{n,R}$ by at most
$2(1+2C_d)RW(H)/n$. For repeated positions one may ignore zero-length
pairs and still count the other indices in defining the outside
distance. The bounded-difference argument of Appendix~\ref{sec:limit}
gives summable exponential tails and $L^1$ convergence to the mean
in the sense $T_{n,R}-\mathbb E T_{n,R}\to0$.
Taking all integer $R$ gives the asserted lower bounds.

For bounded support select one endpoint per qualifying pair. The
balls of radius $\ell a/2$ about these endpoints have disjoint
interiors and fit in a fixed bounded ball. Thus $\sum a^d$ is
uniformly bounded, and the omitted normalized sum is at most
$W(H)R^{1-d}\sum a^d$. This proves both modes of convergence.
\end{proof}

For the fixed polygonal $W$ the coefficient has the asymptotic
\[
 K_d\sim\frac{W'(\ell+)\ell^{-d}}{4\sqrt{2\pi e d}}
 \quad (d\to\infty).
\]
Indeed the intersection is contained in the ball of radius
$\sqrt{z^2-1/4}$ about the midpoint, so $F_d(z)/(2z^d)$ tends to
one uniformly with exponentially small error. Integrating $z^{-d-1}$
on the first linear segment gives the leading term, and
$v_d^{1/d}\sim\sqrt{2\pi e/d}$ by Stirling's formula.
This asymptotic concerns the guaranteed pair contribution only.

\appendix
\section{A direct limit argument for the cube}\label{sec:limit}
For completeness we give the special case of the classical limit
results needed here. Let \(F_n\) stand for either length in the unit
cube, with value zero on zero or one point. Write \(a_n=\mathbb E F_n\).
Adding or removing a point changes the length by at most a universal
constant \(C\). For insertion, attach it to an old point at cost at
most \(\sqrt3\). For deletion the Steiner length can only decrease,
since the removed terminal may still be used as an extra vertex.
For the MST, reconnect the former neighbors of the deleted vertex
in a path. There are at most 27 such neighbors. In fact the angles
between incident edges are at least \(60^\circ\), since otherwise
one can replace the longer edge by a shorter one. The corresponding
unit directions are at mutual distance at least one. Disjoint open
balls of radius \(1/2\) about the directions fit inside a ball of
radius \(3/2\). Coincidences can simply be treated as single points.
We may use \(C=27\sqrt3\).

Partition into \(m^3\) equal cubes and connect their local trees by
visiting one representative of each nonempty cube in a snake order.
The connections have length at most \(C m^2\), by bounding each
representative detour by twice the cell diameter and following the
centres of all the cubes, including empty ones. By scaling and conditioning
on the cell counts,
\[
 a_n\le m^2(\mathbb E a_X+C),\qquad X\sim{\rm Bin}(n,m^{-3}).
\]
Fix an integer \(j\ge1\) and take \(m=\lfloor(n/j)^{1/3}\rfloor\).
Then \(\mathbb E X\to j\). Coupling different sample sizes with one
infinite sequence of uniform points gives
\(\mathbb E a_X\le a_j+C\mathbb E|X-j|\le a_j+C\sqrt j+o(1)\).
Thus
\[
 \limsup_{n\to\infty}a_n/n^{2/3}
       \le (a_j+C\sqrt{j}+C)/j^{2/3}.
\]
Taking \(j\to\infty\) on a subsequence realizing the lower limit
proves convergence of the means.

Lastly expose the \(n\) points in order. Each increment of the
conditional expectation martingale has conditional mean zero and
absolute value at most \(2C\), by replacing one point. Its conditional
exponential moment at \(t\) is at most \(\cosh(2Ct)\le e^{2C^2t^2}\)
by the chord bound for the exponential. Iteration and Markov's
inequality with \(t=\varepsilon n^{-1/3}/(4C^2)\), applied to both
signs, give
\[
 \Pr\{|F_n-a_n|\ge\varepsilon n^{2/3}\}
     \le 2\exp\{-\varepsilon^2 n^{1/3}/(8C^2)\}.
\]
These probabilities are summable for every positive \(\varepsilon\).
Almost-sure convergence follows, and the martingale variance bound
\(4C^2 n\) also gives convergence in mean after normalization.

\section*{Data and code availability}
The calculations use deterministic inputs specified in the paper.
No observed or simulated data enter the bounds. The
\href{https://github.com/Hazenix/euclidean-trees-3d/tree/v1.0.0/code}{verification programs}
and \href{https://github.com/Hazenix/euclidean-trees-3d/tree/v1.0.0/expected}{reference outputs}
are archived with the
\href{https://github.com/Hazenix/euclidean-trees-3d/releases/tag/v1.0.0}{v1.0.0 release} and the earlier
\href{https://github.com/Hazenix/euclidean-trees-3d/releases/tag/v0.2.0-rc.1}{integrated review version}.
This article retains its mathematical bounds. The new component estimates
and the isolated-pair reward replace the corresponding terms in the
\href{https://github.com/Hazenix/euclidean-trees-3d/releases/tag/v0.1.0-rc.2}{earlier paper and supplement}.

\section*{A note on the use of AI}
Zhehui Bi supplied the research brief and verified the information and references in the associated catalogue contribution.
The brief proposed the problem, a two- and three-step estimate
and a complement-Laplacian approach. On 27--28 December 2026, \href{https://openai.com/codex/}{OpenAI Codex}
and cooperating model sessions were asked to disprove the proposed
bounds, develop improvements and construct reproducible certificates.
The systems carried out most mathematical derivations, searched
the literature, wrote and ran the software, drafted the text and
generated the plotting code. Inputs included the brief, the project
files and the cited literature. Exact build identifiers for all model
sessions were not recorded. The checks included separate model
contexts working from an earlier public draft.

One attempted deletion argument allowed repeated colours on opposite
sides of a split. A five-leaf example exposed the problem and led to the
ordering used in Section~\ref{sec:steiner}. A joint convexity argument
for short paths also failed. The proof instead differentiates a probability
of avoiding activated pairs. Independent arithmetic implementations can
detect numerical errors but share mathematical assumptions. The model
checks are internal. No independent human verification is claimed.

\begingroup
\small\raggedright

\endgroup
\end{document}